%% file: main.tex
\documentclass[11pt,a4paper]{article}
\PassOptionsToPackage{table}{xcolor}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,tikz,fancyhdr,booktabs}
\usepackage[margin=23mm,top=23.5mm,bottom=24mm,headheight=15pt]{geometry}
\definecolor{ink}{HTML}{19344A}\definecolor{sea}{HTML}{00675F}\definecolor{rust}{HTML}{A0421D}
\usepackage[colorlinks,urlcolor=sea,citecolor=sea,linkcolor=sea,pdftitle={When do pairwise leaf marginals determine the joint law?}]{hyperref}
\newcommand{\running}{Statement and proof strategy}
\newcommand{\E}{\mathbb E}\newcommand{\Var}{\operatorname{Var}}
\newcommand{\para}[1]{\par\textcolor{sea}{\bfseries #1.}\enspace}
\newcommand{\head}[1]{{\color{ink}\sffamily\Large\bfseries #1\par}\smallskip}

\newcommand{\place}[2]{\phantomsection\pdfbookmark[1]{#1}{#2}\label{#2}}
\newcommand{\pp}{\mathbb P}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\cov}{\operatorname{Cov}}
\newcommand{\topline}[1]{{\sffamily\bfseries\color{sea}\small #1\par}}
\begin{document}
\fontsize{11.5}{14.5}\selectfont
\place{The threshold}{main}
\topline{PROBABILITY ON FINITE GRAPHS}
{\sffamily\bfseries\color{ink}\fontsize{24}{27}\selectfont
When do pairwise leaf marginals\\determine the joint law?\par}
{\sffamily\large Uniform independent sets and a sharp bound on unobserved leaves\par}
\vspace{3mm}
\para{Abstract}
Choose an independent set uniformly from a finite tree and observe its membership indicators at two or more labelled leaves. We prove that exact pairwise marginals determine the joint law on the labels whenever each candidate tree has at most five unlabelled leaves. This uniform bound over all label counts is sharp. Two trees with three and six unlabelled leaves agree on every pair of their 18 labels. Their probability difference factors into three contrasts, one per group of six. Three labels can detect a difference, while nine specified labels are necessary and sufficient to retain the full total variation distance. If instead the two trees have at most nine unlabelled leaves in total, the pair tables and the exact expectation of one sign-adjusted triple count suffice. The main results have Lean proofs.

\para{Experiment}
Let $G$ be a finite connected simple tree. Give every independent vertex set, including the empty set, the same probability. Thus the hard-core activity is one. Let $\ell$ inject a common label set $I$ of size $k\ge2$ into the degree-one vertices. Write $h_G$ for the number of degree-one vertices outside $\ell(I)$, and $X_i$ for the indicator that $\ell(i)$ is in the set. Unobserved internal vertices are unrestricted. For $A,B\subseteq I$ let
\[
  p_G(A,B)=\frac{\#\{S\text{ independent in }G:\ell(A)\subseteq S,\ \ell(B)\cap S=\varnothing\}}
  {\#\{S\text{ independent in }G\}}.
\]
Define $D(h)$ for integers $h\ge0$ by the following universal implication. For every finite label set $I$ of size at least two and every pair of such trees $T,U$ with $h_T,h_U\le h$, equality $p_T(A,B)=p_U(A,B)$ for disjoint $A,B$ with $|A\cup B|=2$ implies equality for all $A,B$.

\begin{center}\colorbox{sea!7}{\parbox{.91\linewidth}{\vspace{2mm}
\textbf{\color{sea}Theorem 1.}\quad $D(h)$ holds if and only if $h\le5$.
\quad The tree orders may differ.
\vspace{2mm}}}\end{center}

This formulation uses exact probabilities. Summing over another label recovers either singleton probability. Full assignments determine every partial assignment by summation, and inconsistent requirements have probability zero. When $k=2$ the conclusion is immediate.

\para{Scope}
The number of internal vertices is unrestricted. No sampling guarantee is claimed. The six-leaf obstruction uses different orders and $(h_T,h_U)=(3,6)$. It leaves open the restrictions to equal orders or equal actual numbers of unlabelled leaves.

\para{Relation to earlier work}
Masumoto [4, Theorem 1] recovers the \emph{tree} from triples and lower marginals with up to two missing leaves per candidate. At three, even all labelled counts by size can agree on nonisomorphic trees. We ask how long pairs still determine the \emph{distribution} after the tree ceases to be identifiable. Combined with [4], Theorem 1 also gives tree identification from pairs at budget two. See Appendix B and p.~\pageref{regimes} for the two thresholds.

{\small\textsf{MSC 2020}\quad 05C05, 05C69, 60C05.\quad\textsf{Keywords}\quad independent sets, latent trees, identifiability.}

\newpage
\input{Introduction.tex}
\place{How to read the proof}{strategy}
\head{What three pair tables leave undetermined}
Consider three observed leaves whose paths meet at a branch $v$. If we learn whether $v$ was selected, the three directions become independent. Put $p=\pp(X_v=1)$, $V=p(1-p)$ and let $\beta_i$ be the change in the conditional mean of $X_i$ as $X_v$ changes from 0 to 1. For labels in different directions,
\[
 C_{ij}=\cov(X_i,X_j)=V\beta_i\beta_j,\qquad
 \frac{C_{ij}C_{ik}}{C_{jk}}=V\beta_i^2 .
\]
The three pair tables give the ratio on the right. They fix the relative signs of the slopes, leaving a common sign and the split between variance and slope magnitude to be determined.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \x/\y/\z in {-2.2/-1/i,0/1.3/j,2.2/-1/k}{
\draw[ink,thick](0,0)--(\x,\y);
\fill[sea](\x,\y)circle(3pt);
\node[anchor=west] at (\x+.1,\y) {$\z$};}
\draw[rust,thick](0,0)--(-1,.75)--(-1.65,.75);
\fill[rust](-1.72,.68) rectangle (-1.58,.82);
\node[anchor=east,text=rust] at (-1.84,.75){unobserved leaf};
\filldraw[fill=white,draw=ink,thick](0,0)circle(4pt);
\node[right] at (.12,.1){$v$};
\node[text width=5.5cm,anchor=west,align=left] at (3,.15){Lines to labels can represent paths. An extra path changes the odds at $v$ by a rational factor. Only certain factors can be obtained with few hidden leaves.};
\end{tikzpicture}
\end{center}
\para{Proof of Theorem 1, using the local estimates below}
The pair data identify the branching points of the labelled span. At each branch the slopes in one tree are all a common nonzero multiple of those in the other. If every multiplier is one, all branch means and reduced edge tables agree, so the label laws agree (\S1).

Suppose otherwise. Charge each direction the number of hidden leaves it contains in both candidates together. A discrepancy costs at least one in \emph{every} direction (\S2). At the ends of the subtree of discrepant branches, the outward costs and extra branches consume at least five leaves per end. Two ends would spend the entire ten. Their connecting path rules out equality (\S8). Thus the discrepancy is confined to one branch, which must have three directions (\S9).

At that branch two directions of cost one cannot coexist (\S10). The remaining short list follows by counting to ten (\S11). To compare paths of arbitrary length, take two independent readings conditional on the same branch bit. A ratio of their table entries eliminates the unknown exterior activity (\S13). The resulting length and sign tests rule out every allocation (\S\S14--18). This proves $D(5)$ and hence every smaller bound. Figure 1 and its calculation refute $D(6)$ and hence every larger bound. \hfill$\square$

\para{Reading routes}
The example on pp.~\pageref{trees}--\pageref{tv} is independent of the positive proof, mapped on p.~\pageref{map}. Appendix A (p.~\pageref{oriented}) treats the extra statistic. See p.~\pageref{audit} for formal verification.

\para{A recovery procedure under a promise}
Given realizable rational pair tables and the promise $h\le5$, enumerate trees with valid labels and missing count by order, compute their pair tables, and return the first matching law. Existence ensures termination and the theorem ensures correctness. This procedure gives no rejection algorithm on unrealizable input.

\newpage
\renewcommand{\running}{A pair of trees with the same pair tables}
\place{The 45- and 43-vertex trees}{trees}
\head{A counterexample in three groups}
There are three copies of a common rooted tree. At its root $y$ attach three direct leaves, a child with two leaves and another child with one leaf. In group $j=0,1,2$, the sibling pair has labels $6j,6j+1$, the lone grandchild $6j+2$ and the direct leaves $6j+3,6j+4,6j+5$. The shaded regions show all vertices of the copies.
\begin{center}
\topline{T \quad 45 vertices \quad / \quad 3 unobserved leaves}
\input{GraphT.tex}\par
\topline{U \quad 43 vertices \quad / \quad 6 unobserved leaves}
\input{GraphU.tex}
\end{center}
\textbf{Figure 1.} Every vertex is drawn. Numbers are observed labels, \textcolor{sea}{teal} marks the direct leaves, \textcolor{rust}{squares} are unobserved leaves and hollow circles are internal vertices. In both trees $o$ is the central vertex. The plot uses the edge lists, with a labelled rooted-tree check against the Lean parent arrays.

In $T$ the three paths $o$--$y$ have three edges each. A fourth neighbour of $o$ has a leaf child and, three edges away from that neighbour, a fork with arms of lengths one and five. In $U$ the three paths have two edges each. Each intermediate vertex carries a three-edge path. Three further leaves attach directly to $o$.
\newpage
\place{The signed probability difference}{factor}
\head{Why a whole group can hide the difference}
Fix a consistent partial assignment in each group. Locally let $q_i,p_i$ indicate whether bit $i$ may be 0 or 1 and put $r_i=q_i+p_i$. The two counts inside a group when $y$ is vacant and occupied are respectively
\[
 a=(r_0r_1+q_0q_1)(r_2+q_2)r_3r_4r_5,\qquad
 b=r_0r_1r_2q_3q_4q_5 .
\]
For example, the parent of the sibling pair is either empty, freeing both leaves, or occupied, forcing both empty. Without constraints $(a,b)=(120,8)$. The contrast $u=a-15b$ is 120 times the difference of the two conditional probabilities.

\para{Counting from the centre}
Let $(a_j,b_j)$ denote the counts for group $j$. Fix $X_o$, sum over the intervening paths, then multiply the independent choices in the three directions and the remaining forest.
\begin{center}
\begin{tabular}{ccccc}
\toprule
 & \multicolumn{2}{c}{one group and its path} &\multicolumn{2}{c}{remaining forest}\\
$X_o$ & $T$ & $U$ & $T$ & $U$\\\midrule
0 & $3a+2b$ & $8a+5b$ &248&8\\
1 & $2a+b$ & $5a+5b$ &188&1\\\bottomrule
\end{tabular}
\end{center}
For $U$ the three-edge side path gives five choices when unrestricted and three when its first vertex must be empty. For $T$ record (total, root vacant). The fork's two arms give $(26,8)$. Three successive additions of a parent, $(x,y)\mapsto(x+y,x)$, give $(94,60)$. Multiplying by the one-leaf pair gives $(188,60)$ and adding the last parent gives $(248,188)$.

Thus the count in $T$ is $248\prod_j(3a_j+2b_j)+188\prod_j(2a_j+b_j)$ and in $U$ it is $8\prod_j(8a_j+5b_j)+\prod_j(5a_j+5b_j)$. Substituting $(120,8)$ gives $Z_T=16\,050\,591\,744$ and $Z_U=8\,262\,144\,000$. Dividing by the respective totals and collecting the eight coefficients gives, for the specified event $E$,
\[
 \boxed{\displaystyle\pp_T(E)-\pp_U(E)=
 \frac{u_0 u_1 u_2}{4\,012\,647\,936\,000}}\qquad (u_j=a_j-15b_j).
\]
Summing out a group replaces its factor by zero. Consequently the trees agree even on two entire groups.

\para{Converse}
We always have $a>0$. If $b>0$, it is a power of two. For $a=15b$ the first bracket in $a$ must equal five, forcing both siblings free. The second must then equal three, forcing the lone grandchild free. Now $b=8$, so the three direct leaves must all be free too. Thus the difference is nonzero exactly when the specification touches all three groups. This includes every complete assignment.
\newpage
\place{Three leaves versus nine}{tv}
\head{Detection and retention require different data}
All $\binom{18}{2}=153$ pair tables agree. Exactly $6^3=216$ of $\binom{18}{3}=816$ triples distinguish the laws. For each such triple all eight cells differ. Below we take one sibling, one lone grandchild and one direct leaf, in that order. The last column gives the sign of the difference $T-U$, whose magnitude is $3/835\,968\,320$ throughout.
\begin{center}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{crrc}
\toprule
$(X_0,X_8,X_{15})$& $T$ & $U$ & sign\\\midrule
000&$1603688/7837203$&$352217/1721280$&$-$\\
001&$1970975/10449604$&$108221/573760$&$+$\\
010&$826588/7837203$&$181543/1721280$&$+$\\
011&$1015875/10449604$&$55779/573760$&$-$\\
100&$1087391/7837203$&$238823/1721280$&$+$\\
101&$1336415/10449604$&$73379/573760$&$-$\\
110&$560476/7837203$&$123097/1721280$&$-$\\
111&$688815/10449604$&$37821/573760$&$+$\\\bottomrule
\end{tabular}
\end{center}
Alternation follows because summing over any bit gives zero difference. Both laws have full support on all $2^{18}$ assignments, since a set of the marked leaves alone is independent. This differs from the example of two laws supported on opposite parities.

\para{Theorem 2 (specific to Figure 1)}
A projection to observed coordinates retains the full total variation distance if and only if it retains the nine direct leaves
\[
                   J=\{3,4,5,9,10,11,15,16,17\}.
\]
Consequently $J$ is the unique smallest such set and exactly $2^9$ projections retain the full distance.

\para{Proof}
At a complete group state $u>0$ if a direct leaf is occupied, since $b=0$. Otherwise $b=1$ and $a\le4$, so $u<0$. The sum of the positive entries is $7\cdot5\cdot3=105$ and the negative entries sum to $-105$. With $\mu_T,\mu_U$ the laws on the labels, the factorization gives
\[
 \TV(\mu_T,\mu_U)=\tfrac12\sum_x|\mu_T(x)-\mu_U(x)|
 =\frac{210^3}{2\cdot4\,012\,647\,936\,000}
 =\frac{3087}{2675098624}.
\]
The difference is positive exactly when an odd number of groups have an occupied direct leaf. Thus $J$ determines its sign, so marginalizing outside $J$ loses nothing. If a direct leaf is omitted, the empty assignment and the assignment occupying that leaf alone project to the same state with opposite signs. The triangle inequality is then strict. \hfill$\square$

Here total variation is the largest probability difference in absolute value over all events. The minimum concerns retained coordinates. A single bit computed after inspecting $J$ can encode the maximizing event. Detection alone requires only three suitably chosen leaves.
\newpage
\renewcommand{\running}{Proof of the positive implication}
\input{Roadmap.tex}
\place{Detailed proof of the five-leaf implication}{positive}
\input{PartI.tex}
\input{Width.tex}
\input{PartII.tex}

\input{Appendix.tex}
\end{document}

%% file: Introduction.tex
\place{What changes at three and at six?}{regimes}
\head{Two thresholds for the same experiment}
Suppose we know every pair table perfectly. One way to predict a simultaneous event would be to reconstruct the tree first. Theorem 1 shows that this intermediate task can be impossible even when every such prediction is unique.

\para{Comparison with the earlier preprint}
The following table concerns \emph{uniform guarantees} over all label counts $k\ge2$ and all pairs of trees with at most $h$ missing leaves apiece. Each column states what its own data determine. Trees are compared up to isomorphism fixing each label.
\begin{center}
\renewcommand{\arraystretch}{1.3}
\begin{tabular}{@{}lcc@{}}
\toprule
 & Full observed law & Pair tables\\
Budget & determines the labelled tree & determine the full observed law\\\midrule
$0\le h\le2$ & Yes, by [4] & Yes\\
\rowcolor{sea!7}$3\le h\le5$ & No, by [4] & \textbf{Yes}\\
$h\ge6$ & No, by [4] & No, by Figure 1\\\bottomrule
\end{tabular}
\end{center}

For the first column, [4, Theorem 1] actually uses at most three labels per marginal for the positive result. Its \S8, p.~9, \emph{Any number of labels}, gives for \emph{every} $k\ge2$ two nonisomorphic labelled trees of the same order with three hidden leaves apiece. For each assignment, even the generating polynomial counting independent sets by size agrees. Evaluating at one and normalizing gives the same observed law. So in the middle row no procedure can always identify the tree, even given more information than we use to identify the law.

The second column is Theorem 1 of the present paper. Its failure at six needs only \emph{one} label count. We use 18. We do not assert ambiguity at every count or for every instance. With two labels the pair table is already the full law, for any budget.

\para{Why a restriction on the model matters}
In a general binary star, let three leaves be conditionally independent given a hidden bit $H$. Write $p=\pp(H=1)$ and give each leaf success probability $q_h$ conditional on $H=h$. The probability that $j$ specified leaves all succeed is $m_j=(1-p)q_0^j+pq_1^j$.
\begin{center}
\begin{tabular}{@{}lcccccc@{}}
\toprule
 & $p$ & $q_0$ & $q_1$ & $m_1$ & $m_2$ & $m_3$\\\midrule
A & $1/2$ & $1/4$ & $3/8$ & $5/16$ & $13/128$ & $280/8192$\\
B & $1/5$ & $9/32$ & $7/16$ & $5/16$ & $13/128$ & $283/8192$\\\bottomrule
\end{tabular}
\end{center}
Every pair table agrees by subtraction, but the third moment differs. These are unrestricted latent models. Both allow simultaneous occupation at the ends of an edge. On our trees that state is forbidden, and the effective transition probabilities must come from counting independent sets.

\para{Exact data}
Even the 18-label witness has total variation distance only about $1.154\cdot10^{-6}$. We assume exact probabilities throughout and obtain no finite-sample guarantee.
\newpage

%% file: GraphT.tex
\begin{tikzpicture}[line cap=round,x=1cm,y=1cm]
\coordinate (v0) at (0.000,0.000);
\coordinate (v34) at (-1.350,0.680);
\coordinate (v35) at (-0.440,1.150);
\coordinate (v36) at (0.460,1.150);
\coordinate (v37) at (1.360,1.150);
\coordinate (v38) at (-2.250,0.680);
\coordinate (v39) at (1.360,1.850);
\coordinate (v40) at (2.190,1.150);
\coordinate (v41) at (3.020,1.150);
\coordinate (v42) at (3.850,1.150);
\coordinate (v43) at (4.680,1.150);
\coordinate (v44) at (5.510,1.150);
\coordinate (v1) at (-1.450,-0.610);
\coordinate (v2) at (-2.900,-1.220);
\coordinate (v3) at (-4.350,-1.830);
\coordinate (v4) at (-5.660,-2.730);
\coordinate (v7) at (-4.800,-2.730);
\coordinate (v5) at (-5.990,-3.580);
\coordinate (v6) at (-5.330,-3.580);
\coordinate (v8) at (-4.800,-3.580);
\coordinate (v9) at (-4.070,-2.880);
\coordinate (v10) at (-3.370,-2.880);
\coordinate (v11) at (-2.670,-2.880);
\coordinate (v12) at (0.000,-0.610);
\coordinate (v13) at (0.000,-1.220);
\coordinate (v14) at (0.000,-1.830);
\coordinate (v15) at (-1.310,-2.730);
\coordinate (v18) at (-0.450,-2.730);
\coordinate (v16) at (-1.640,-3.580);
\coordinate (v17) at (-0.980,-3.580);
\coordinate (v19) at (-0.450,-3.580);
\coordinate (v20) at (0.280,-2.880);
\coordinate (v21) at (0.980,-2.880);
\coordinate (v22) at (1.680,-2.880);
\coordinate (v23) at (1.450,-0.610);
\coordinate (v24) at (2.900,-1.220);
\coordinate (v25) at (4.350,-1.830);
\coordinate (v26) at (3.040,-2.730);
\coordinate (v29) at (3.900,-2.730);
\coordinate (v27) at (2.710,-3.580);
\coordinate (v28) at (3.370,-3.580);
\coordinate (v30) at (3.900,-3.580);
\coordinate (v31) at (4.630,-2.880);
\coordinate (v32) at (5.330,-2.880);
\coordinate (v33) at (6.030,-2.880);
\fill[sea!5,rounded corners=4pt] (-6.35,-1.55) rectangle (-2.35,-3.98);
\fill[sea!5,rounded corners=4pt] (-2.00,-1.55) rectangle (2.00,-3.98);
\fill[sea!5,rounded corners=4pt] (2.35,-1.55) rectangle (6.35,-3.98);
\draw[ink!77,line width=.75pt] (v0)--(v1);
\draw[ink!77,line width=.75pt] (v0)--(v12);
\draw[ink!77,line width=.75pt] (v0)--(v23);
\draw[ink!77,line width=.75pt] (v0)--(v34);
\draw[ink!77,line width=.75pt] (v1)--(v2);
\draw[ink!77,line width=.75pt] (v2)--(v3);
\draw[ink!77,line width=.75pt] (v3)--(v4);
\draw[ink!77,line width=.75pt] (v3)--(v7);
\draw[ink!77,line width=.75pt] (v3)--(v9);
\draw[ink!77,line width=.75pt] (v3)--(v10);
\draw[ink!77,line width=.75pt] (v3)--(v11);
\draw[ink!77,line width=.75pt] (v4)--(v5);
\draw[ink!77,line width=.75pt] (v4)--(v6);
\draw[ink!77,line width=.75pt] (v7)--(v8);
\draw[ink!77,line width=.75pt] (v12)--(v13);
\draw[ink!77,line width=.75pt] (v13)--(v14);
\draw[ink!77,line width=.75pt] (v14)--(v15);
\draw[ink!77,line width=.75pt] (v14)--(v18);
\draw[ink!77,line width=.75pt] (v14)--(v20);
\draw[ink!77,line width=.75pt] (v14)--(v21);
\draw[ink!77,line width=.75pt] (v14)--(v22);
\draw[ink!77,line width=.75pt] (v15)--(v16);
\draw[ink!77,line width=.75pt] (v15)--(v17);
\draw[ink!77,line width=.75pt] (v18)--(v19);
\draw[ink!77,line width=.75pt] (v23)--(v24);
\draw[ink!77,line width=.75pt] (v24)--(v25);
\draw[ink!77,line width=.75pt] (v25)--(v26);
\draw[ink!77,line width=.75pt] (v25)--(v29);
\draw[ink!77,line width=.75pt] (v25)--(v31);
\draw[ink!77,line width=.75pt] (v25)--(v32);
\draw[ink!77,line width=.75pt] (v25)--(v33);
\draw[ink!77,line width=.75pt] (v26)--(v27);
\draw[ink!77,line width=.75pt] (v26)--(v28);
\draw[ink!77,line width=.75pt] (v29)--(v30);
\draw[ink!77,line width=.75pt] (v34)--(v35);
\draw[ink!77,line width=.75pt] (v34)--(v38);
\draw[ink!77,line width=.75pt] (v35)--(v36);
\draw[ink!77,line width=.75pt] (v36)--(v37);
\draw[ink!77,line width=.75pt] (v37)--(v39);
\draw[ink!77,line width=.75pt] (v37)--(v40);
\draw[ink!77,line width=.75pt] (v40)--(v41);
\draw[ink!77,line width=.75pt] (v41)--(v42);
\draw[ink!77,line width=.75pt] (v42)--(v43);
\draw[ink!77,line width=.75pt] (v43)--(v44);
\filldraw[fill=white,draw=ink,line width=1pt] (v0) circle (3.70pt);
\filldraw[fill=white,draw=ink,line width=1pt] (v34) circle (2.35pt);
\filldraw[fill=white,draw=ink,line width=1pt] (v35) circle (2.35pt);
\filldraw[fill=white,draw=ink,line width=1pt] (v36) circle (2.35pt);
\filldraw[fill=white,draw=ink,line width=1pt] (v37) circle (2.35pt);
\node[fill=rust,inner sep=2.4pt] at (v38) {};
\node[fill=rust,inner sep=2.4pt] at (v39) {};
\filldraw[fill=white,draw=ink,line width=1pt] (v40) circle (2.35pt);
\filldraw[fill=white,draw=ink,line width=1pt] (v41) circle (2.35pt);
\filldraw[fill=white,draw=ink,line width=1pt] (v42) circle (2.35pt);
\filldraw[fill=white,draw=ink,line width=1pt] (v43) circle (2.35pt);
\node[fill=rust,inner sep=2.4pt] at (v44) {};
\filldraw[fill=white,draw=ink,line width=1pt] (v1) circle (2.35pt);
\filldraw[fill=white,draw=ink,line width=1pt] (v2) circle (2.35pt);
\filldraw[fill=white,draw=ink,line width=1pt] (v3) circle (2.35pt);
\filldraw[fill=white,draw=ink,line width=1pt] (v4) circle (2.35pt);
\filldraw[fill=white,draw=ink,line width=1pt] (v7) circle (2.35pt);
\node[circle,minimum size=4.7mm,inner sep=0pt,font=\sffamily\bfseries\scriptsize,fill=ink,text=white] at (v5) {0};
\node[circle,minimum size=4.7mm,inner sep=0pt,font=\sffamily\bfseries\scriptsize,fill=ink,text=white] at (v6) {1};
\node[circle,minimum size=4.7mm,inner sep=0pt,font=\sffamily\bfseries\scriptsize,fill=ink,text=white] at (v8) {2};
\node[circle,minimum size=4.7mm,inner sep=0pt,font=\sffamily\bfseries\scriptsize,fill=sea,text=white] at (v9) {3};
\node[circle,minimum size=4.7mm,inner sep=0pt,font=\sffamily\bfseries\scriptsize,fill=sea,text=white] at (v10) {4};
\node[circle,minimum size=4.7mm,inner sep=0pt,font=\sffamily\bfseries\scriptsize,fill=sea,text=white] at (v11) {5};
\filldraw[fill=white,draw=ink,line width=1pt] (v12) circle (2.35pt);
\filldraw[fill=white,draw=ink,line width=1pt] (v13) circle (2.35pt);
\filldraw[fill=white,draw=ink,line width=1pt] (v14) circle (2.35pt);
\filldraw[fill=white,draw=ink,line width=1pt] (v15) circle (2.35pt);
\filldraw[fill=white,draw=ink,line width=1pt] (v18) circle (2.35pt);
\node[circle,minimum size=4.7mm,inner sep=0pt,font=\sffamily\bfseries\scriptsize,fill=ink,text=white] at (v16) {6};
\node[circle,minimum size=4.7mm,inner sep=0pt,font=\sffamily\bfseries\scriptsize,fill=ink,text=white] at (v17) {7};
\node[circle,minimum size=4.7mm,inner sep=0pt,font=\sffamily\bfseries\scriptsize,fill=ink,text=white] at (v19) {8};
\node[circle,minimum size=4.7mm,inner sep=0pt,font=\sffamily\bfseries\scriptsize,fill=sea,text=white] at (v20) {9};
\node[circle,minimum size=4.7mm,inner sep=0pt,font=\sffamily\bfseries\scriptsize,fill=sea,text=white] at (v21) {10};
\node[circle,minimum size=4.7mm,inner sep=0pt,font=\sffamily\bfseries\scriptsize,fill=sea,text=white] at (v22) {11};
\filldraw[fill=white,draw=ink,line width=1pt] (v23) circle (2.35pt);
\filldraw[fill=white,draw=ink,line width=1pt] (v24) circle (2.35pt);
\filldraw[fill=white,draw=ink,line width=1pt] (v25) circle (2.35pt);
\filldraw[fill=white,draw=ink,line width=1pt] (v26) circle (2.35pt);
\filldraw[fill=white,draw=ink,line width=1pt] (v29) circle (2.35pt);
\node[circle,minimum size=4.7mm,inner sep=0pt,font=\sffamily\bfseries\scriptsize,fill=ink,text=white] at (v27) {12};
\node[circle,minimum size=4.7mm,inner sep=0pt,font=\sffamily\bfseries\scriptsize,fill=ink,text=white] at (v28) {13};
\node[circle,minimum size=4.7mm,inner sep=0pt,font=\sffamily\bfseries\scriptsize,fill=ink,text=white] at (v30) {14};
\node[circle,minimum size=4.7mm,inner sep=0pt,font=\sffamily\bfseries\scriptsize,fill=sea,text=white] at (v31) {15};
\node[circle,minimum size=4.7mm,inner sep=0pt,font=\sffamily\bfseries\scriptsize,fill=sea,text=white] at (v32) {16};
\node[circle,minimum size=4.7mm,inner sep=0pt,font=\sffamily\bfseries\scriptsize,fill=sea,text=white] at (v33) {17};
\node[anchor=west,text=ink] at (.2,.05) {$o$};
\end{tikzpicture}

%% file: GraphU.tex
\begin{tikzpicture}[line cap=round,x=1cm,y=1cm]
\coordinate (v0) at (0.000,0.000);
\coordinate (v40) at (-0.740,0.900);
\coordinate (v41) at (0.000,0.900);
\coordinate (v42) at (0.740,0.900);
\coordinate (v1) at (-3.219,-0.920);
\coordinate (v2) at (-3.839,-0.920);
\coordinate (v3) at (-4.459,-0.920);
\coordinate (v4) at (-5.079,-0.920);
\coordinate (v5) at (-4.350,-1.830);
\coordinate (v6) at (-5.660,-2.730);
\coordinate (v9) at (-4.800,-2.730);
\coordinate (v7) at (-5.990,-3.580);
\coordinate (v8) at (-5.330,-3.580);
\coordinate (v10) at (-4.800,-3.580);
\coordinate (v11) at (-4.070,-2.880);
\coordinate (v12) at (-3.370,-2.880);
\coordinate (v13) at (-2.670,-2.880);
\coordinate (v14) at (0.000,-0.920);
\coordinate (v15) at (0.620,-0.920);
\coordinate (v16) at (1.240,-0.920);
\coordinate (v17) at (1.860,-0.920);
\coordinate (v18) at (0.000,-1.830);
\coordinate (v19) at (-1.310,-2.730);
\coordinate (v22) at (-0.450,-2.730);
\coordinate (v20) at (-1.640,-3.580);
\coordinate (v21) at (-0.980,-3.580);
\coordinate (v23) at (-0.450,-3.580);
\coordinate (v24) at (0.280,-2.880);
\coordinate (v25) at (0.980,-2.880);
\coordinate (v26) at (1.680,-2.880);
\coordinate (v27) at (3.219,-0.920);
\coordinate (v28) at (3.839,-0.920);
\coordinate (v29) at (4.459,-0.920);
\coordinate (v30) at (5.079,-0.920);
\coordinate (v31) at (4.350,-1.830);
\coordinate (v32) at (3.040,-2.730);
\coordinate (v35) at (3.900,-2.730);
\coordinate (v33) at (2.710,-3.580);
\coordinate (v34) at (3.370,-3.580);
\coordinate (v36) at (3.900,-3.580);
\coordinate (v37) at (4.630,-2.880);
\coordinate (v38) at (5.330,-2.880);
\coordinate (v39) at (6.030,-2.880);
\fill[sea!5,rounded corners=4pt] (-6.35,-1.55) rectangle (-2.35,-3.98);
\fill[sea!5,rounded corners=4pt] (-2.00,-1.55) rectangle (2.00,-3.98);
\fill[sea!5,rounded corners=4pt] (2.35,-1.55) rectangle (6.35,-3.98);
\draw[ink!77,line width=.75pt] (v0)--(v1);
\draw[ink!77,line width=.75pt] (v0)--(v14);
\draw[ink!77,line width=.75pt] (v0)--(v27);
\draw[ink!77,line width=.75pt] (v0)--(v40);
\draw[ink!77,line width=.75pt] (v0)--(v41);
\draw[ink!77,line width=.75pt] (v0)--(v42);
\draw[ink!77,line width=.75pt] (v1)--(v2);
\draw[ink!77,line width=.75pt] (v1)--(v5);
\draw[ink!77,line width=.75pt] (v2)--(v3);
\draw[ink!77,line width=.75pt] (v3)--(v4);
\draw[ink!77,line width=.75pt] (v5)--(v6);
\draw[ink!77,line width=.75pt] (v5)--(v9);
\draw[ink!77,line width=.75pt] (v5)--(v11);
\draw[ink!77,line width=.75pt] (v5)--(v12);
\draw[ink!77,line width=.75pt] (v5)--(v13);
\draw[ink!77,line width=.75pt] (v6)--(v7);
\draw[ink!77,line width=.75pt] (v6)--(v8);
\draw[ink!77,line width=.75pt] (v9)--(v10);
\draw[ink!77,line width=.75pt] (v14)--(v15);
\draw[ink!77,line width=.75pt] (v14)--(v18);
\draw[ink!77,line width=.75pt] (v15)--(v16);
\draw[ink!77,line width=.75pt] (v16)--(v17);
\draw[ink!77,line width=.75pt] (v18)--(v19);
\draw[ink!77,line width=.75pt] (v18)--(v22);
\draw[ink!77,line width=.75pt] (v18)--(v24);
\draw[ink!77,line width=.75pt] (v18)--(v25);
\draw[ink!77,line width=.75pt] (v18)--(v26);
\draw[ink!77,line width=.75pt] (v19)--(v20);
\draw[ink!77,line width=.75pt] (v19)--(v21);
\draw[ink!77,line width=.75pt] (v22)--(v23);
\draw[ink!77,line width=.75pt] (v27)--(v28);
\draw[ink!77,line width=.75pt] (v27)--(v31);
\draw[ink!77,line width=.75pt] (v28)--(v29);
\draw[ink!77,line width=.75pt] (v29)--(v30);
\draw[ink!77,line width=.75pt] (v31)--(v32);
\draw[ink!77,line width=.75pt] (v31)--(v35);
\draw[ink!77,line width=.75pt] (v31)--(v37);
\draw[ink!77,line width=.75pt] (v31)--(v38);
\draw[ink!77,line width=.75pt] (v31)--(v39);
\draw[ink!77,line width=.75pt] (v32)--(v33);
\draw[ink!77,line width=.75pt] (v32)--(v34);
\draw[ink!77,line width=.75pt] (v35)--(v36);
\filldraw[fill=white,draw=ink,line width=1pt] (v0) circle (3.70pt);
\node[fill=rust,inner sep=2.4pt] at (v40) {};
\node[fill=rust,inner sep=2.4pt] at (v41) {};
\node[fill=rust,inner sep=2.4pt] at (v42) {};
\filldraw[fill=white,draw=ink,line width=1pt] (v1) circle (2.35pt);
\filldraw[fill=white,draw=ink,line width=1pt] (v2) circle (2.35pt);
\filldraw[fill=white,draw=ink,line width=1pt] (v3) circle (2.35pt);
\node[fill=rust,inner sep=2.4pt] at (v4) {};
\filldraw[fill=white,draw=ink,line width=1pt] (v5) circle (2.35pt);
\filldraw[fill=white,draw=ink,line width=1pt] (v6) circle (2.35pt);
\filldraw[fill=white,draw=ink,line width=1pt] (v9) circle (2.35pt);
\node[circle,minimum size=4.7mm,inner sep=0pt,font=\sffamily\bfseries\scriptsize,fill=ink,text=white] at (v7) {0};
\node[circle,minimum size=4.7mm,inner sep=0pt,font=\sffamily\bfseries\scriptsize,fill=ink,text=white] at (v8) {1};
\node[circle,minimum size=4.7mm,inner sep=0pt,font=\sffamily\bfseries\scriptsize,fill=ink,text=white] at (v10) {2};
\node[circle,minimum size=4.7mm,inner sep=0pt,font=\sffamily\bfseries\scriptsize,fill=sea,text=white] at (v11) {3};
\node[circle,minimum size=4.7mm,inner sep=0pt,font=\sffamily\bfseries\scriptsize,fill=sea,text=white] at (v12) {4};
\node[circle,minimum size=4.7mm,inner sep=0pt,font=\sffamily\bfseries\scriptsize,fill=sea,text=white] at (v13) {5};
\filldraw[fill=white,draw=ink,line width=1pt] (v14) circle (2.35pt);
\filldraw[fill=white,draw=ink,line width=1pt] (v15) circle (2.35pt);
\filldraw[fill=white,draw=ink,line width=1pt] (v16) circle (2.35pt);
\node[fill=rust,inner sep=2.4pt] at (v17) {};
\filldraw[fill=white,draw=ink,line width=1pt] (v18) circle (2.35pt);
\filldraw[fill=white,draw=ink,line width=1pt] (v19) circle (2.35pt);
\filldraw[fill=white,draw=ink,line width=1pt] (v22) circle (2.35pt);
\node[circle,minimum size=4.7mm,inner sep=0pt,font=\sffamily\bfseries\scriptsize,fill=ink,text=white] at (v20) {6};
\node[circle,minimum size=4.7mm,inner sep=0pt,font=\sffamily\bfseries\scriptsize,fill=ink,text=white] at (v21) {7};
\node[circle,minimum size=4.7mm,inner sep=0pt,font=\sffamily\bfseries\scriptsize,fill=ink,text=white] at (v23) {8};
\node[circle,minimum size=4.7mm,inner sep=0pt,font=\sffamily\bfseries\scriptsize,fill=sea,text=white] at (v24) {9};
\node[circle,minimum size=4.7mm,inner sep=0pt,font=\sffamily\bfseries\scriptsize,fill=sea,text=white] at (v25) {10};
\node[circle,minimum size=4.7mm,inner sep=0pt,font=\sffamily\bfseries\scriptsize,fill=sea,text=white] at (v26) {11};
\filldraw[fill=white,draw=ink,line width=1pt] (v27) circle (2.35pt);
\filldraw[fill=white,draw=ink,line width=1pt] (v28) circle (2.35pt);
\filldraw[fill=white,draw=ink,line width=1pt] (v29) circle (2.35pt);
\node[fill=rust,inner sep=2.4pt] at (v30) {};
\filldraw[fill=white,draw=ink,line width=1pt] (v31) circle (2.35pt);
\filldraw[fill=white,draw=ink,line width=1pt] (v32) circle (2.35pt);
\filldraw[fill=white,draw=ink,line width=1pt] (v35) circle (2.35pt);
\node[circle,minimum size=4.7mm,inner sep=0pt,font=\sffamily\bfseries\scriptsize,fill=ink,text=white] at (v33) {12};
\node[circle,minimum size=4.7mm,inner sep=0pt,font=\sffamily\bfseries\scriptsize,fill=ink,text=white] at (v34) {13};
\node[circle,minimum size=4.7mm,inner sep=0pt,font=\sffamily\bfseries\scriptsize,fill=ink,text=white] at (v36) {14};
\node[circle,minimum size=4.7mm,inner sep=0pt,font=\sffamily\bfseries\scriptsize,fill=sea,text=white] at (v37) {15};
\node[circle,minimum size=4.7mm,inner sep=0pt,font=\sffamily\bfseries\scriptsize,fill=sea,text=white] at (v38) {16};
\node[circle,minimum size=4.7mm,inner sep=0pt,font=\sffamily\bfseries\scriptsize,fill=sea,text=white] at (v39) {17};
\node[anchor=east,text=ink] at (-.22,.05) {$o$};
\end{tikzpicture}

%% file: Roadmap.tex
\place{How the positive proof is organized}{map}
\head{A map of the positive proof}
Once the label distances have located the branch points, the question is local. Can two branches share every pair covariance while giving different conditional effects at their leaves? Call such a branch \emph{bad}. A direction is a component of the tree cut at the branch which contains at least one label. Its cost is the number of hidden leaves in that direction summed across the two candidates.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,thick,font=\small]
\foreach \x/\d/\col in {-4.1/1/sea,0/2/sea,4.1/3/sea}{
\draw[ink](0,1.1)--(\x,0);
\fill[sea!9] (\x-1.48,-.03) rectangle (\x+1.48,-1.48);
\draw[sea] (\x,0)--(\x-.94,-1) (\x,0)--(\x,-1) (\x,0)--(\x+.94,-1);
\fill[ink] (\x,0) circle(2.5pt);
\fill[sea] (\x-.94,-1) circle(3pt) (\x,-1) circle(3pt);
\fill[rust] (\x+.85,-.91) rectangle (\x+1.03,-1.09);
\node at (\x,-1.87) {direction $\d$};}
\draw[rust] (0,1.1)--(1.3,1.83);
\fill[rust] (1.21,1.74) rectangle (1.39,1.92);
\node[right,text=rust] at (1.51,1.83){extra neighbour};
\filldraw[draw=ink,fill=white](0,1.1) circle (4pt);
\node[left] at (-.15,1.38){$v$};
\end{tikzpicture}
\end{center}
In this illustration each direction of one candidate contributes one hidden leaf (a square). A hidden-only component directly at $v$ is charged separately. No leaf is counted twice at the same branch. The two individual budgets remain in force even when a calculation uses their sum.

\para{What to track}
At the branch, odds multiply. In a direction, a chain transmits a nonzero change in conditional probability. Every step reverses its sign. At the first place where two chains disagree, two moments must agree despite different possible conditional values. The order of those values, their relative width and a determinant identity make long chains comparable without a length cut-off on the tree.

\begin{center}
\begin{tabular}{@{}lp{.74\linewidth}@{}}
\toprule
Sections & Purpose\\\midrule
1--3 & Locate branches, remove matching exterior steps and derive the two scores from the response moments.\\
4--7 & Classify directions costing one or two leaves. Prove the four-leaf case and explain how Figure 1 was found.\\
8--9 & With five leaves in each tree, force a unique bad point if the laws differ. Show it has three directions.\\
10 & Eliminate two directions of cost one by comparing relative widths at the actual next reduced vertex.\\
11--15 & List the remaining cost patterns. Use a second reading conditional on the same branch state to cancel the unknown exterior.\\
16--18 & Rule out repeated cost-two directions, then all five final patterns.\\\bottomrule
\end{tabular}
\end{center}
Letters $T,U$ in the positive proof denote generic candidates and can be exchanged to order the local odds. In sections 10--18 the branch odds in $T$ are at least those in $U$. Break ties arbitrarily. Here $m,n$ denote incoming messages, and path lengths count edges.
\newpage

%% file: PartI.tex
\place{1. Calibration on a common reduced tree}{sec1}
\head{1. Calibration on a common reduced tree}
\para{Messages and the reduced tree}
Join the labels by their minimal subtree and suppress its vertices of degree two. This is the reduced tree. Each reduced edge stands for a path, with all off-path components integrated out. We give the reduction here for clarity (compare [4, \S3] and [3, Proposition 3]). For an oriented edge $v\to y$ let $m_{vy}$ be the probability of vacancy of $y$ on its side of the cut, with the edge removed. Write $X_v$ for occupation, $p_v=\E X_v$, $O_v=p_v/(1-p_v)$ and $V_v=p_v(1-p_v)$. With $f(t)=1/(1+t)$,
\[
 m_{vy}=f\left(\prod_{z\sim y,\ z\ne v}m_{yz}\right)\in[1/2,1),\qquad
 O_v=\prod_{y\sim v}m_{vy}.
\]
Conditioning on $X_v=0$ frees its neighbours, while $X_v=1$ forces them vacant. Thus the slope $\beta_{vi}=\E[X_i\mid X_v=1]-\E[X_i\mid X_v=0]$ is the product of $-(1-m)$ along the directed path to $i$. Every vertex has a neighbour, so the odds are strictly below one. For any function of a binary separator its conditional mean is affine in the bit. Thus the slopes multiply along a path, even when some joint cells vanish. All distinct pair correlations have magnitude strictly between zero and one (use also the empty set and singletons). They multiply along paths by binary conditioning.

\para{Geometry and scale}
The additive distances $-\log|\operatorname{corr}(X_i,X_j)|$ determine the subtree spanning the labels after suppressing vertices of degree two. Each branch $v$ is the median of three labels in different directions. Its distances to them follow by half-sums. Its distance to another label $l$ is $\max_i(d(i,l)-d(i,v))$ over the three, since one path passes through $v$. The maximum absolute difference of two distance profiles gives the distance between those vertices by extending to a label. This identifies coincidences and adjacency.

At a branch, $c_{ij}=\operatorname{Cov}(X_i,X_j)=V_v\beta_{vi}\beta_{vj}$ for different directions. Then $V_v\beta_{vi}^2=c_{ij}c_{ik}/c_{jk}$ using three directions. Thus across the two trees $T,U$ a single nonzero signed scale $r$ works for every label, since any two in the same direction can be compared through another direction.
\[
 \beta^T_{vi}=r\beta^U_{vi},\qquad V_v^T r^2=V_v^U .
\]
Call a branch calibrated if its mean and slopes match, bad otherwise. Equivalently $r=1$, since the variance determines $p_v<1/2$. An identical ordered conditional response to even one label calibrates the branch by that label's mean and the nonzero slope.

\para{Full laws}
For a triple separated by $v$, conditional independence gives the central moment $V_v(1-2p_v)\beta_{vi}\beta_{vj}\beta_{vl}$ (compare [2, Corollary 5.5] and [4, \S3]). Equality of this moment for one such triple gives $r(1-2p_v^T)=1-2p_v^U$ by conditioning and cancellation. Squaring and adding $4r^2 V_v^T=4V_v^U$ gives $r^2=1$, hence $r=1$ as $p_v<1/2$. This also shows directly why observations of order at most three suffice for equality of the law without any leaf budget. If all branches are calibrated, the covariance on every reduced edge follows by dividing a cross-label covariance by its two matching outward slopes (one for an endpoint label). Binary means and covariances determine the edge tables. Integrating dangling trees and composing transitions down chains gives a Markov law on the reduced tree. Its edge tables and one root mean determine the whole law.
\newpage
\place{2. Reading one direction from the outside}{sec2}
\head{2. Reading one direction from the outside}
\para{Bookkeeping}
A direction at $v$ is a component after removing $v$ that contains labels. Directions correspond by their label sets. At a bad branch $v$ write $d\ge3$ for its reduced degree. A direction costs the total number of hidden leaves in its two components away from $v$. Extra neighbours outside the span at $v$ each use at least one additional leaf. At any one branch these charges are disjoint. Call a direction of cost one a single, of cost two a double, and so on. Through section 5 assume at most four unmarked leaves per tree. We will identify precisely where this bound must change.

\para{Peeling a common exterior}
If the next reduced vertex $y$ is calibrated or is a label, then $Y_y=\E[X_y\mid X_v]$ has matching first two moments, since its mean is $p_y$ and its variance is $V_v\beta_{vy}^2$. For the latter equality across trees divide $V_v\beta_{vi}^2$ by the common squared slope from $y$ to an outward label $i$ (use one for $y=i$). If $v$ is calibrated its two ordered values match as well. Move from $s=y$ towards $v$. Reaching $v$ occurs simultaneously, since $\Var Y_s=V_s$ exactly there by strict correlation otherwise (the mean gives $V_s$). With common product $w$ of exterior messages and next inward vertex $t$ we have
\[
 Y_s=\frac{w}{1+w}(1-Y_t).
\]
Hence both moments transfer by inverting this affine equation, as does ordered equality when known.

An extra component with just one hidden leaf is a path. A zero-cost direction has identical structure and calibrates its source. A cost-one direction is impossible at a calibrated source. Induct together on the label count in that direction. If $y$ is a branch, one of its at least two outward directions costs zero and calibrates it by induction. None can then cost one. Thus all are identical. Peel until reaching $v$ or the extra path, which can attach at $y$ unless it is a label. For zero cost this proves equality of lengths and of all outward responses. For cost one the ordered values at the attachment cannot agree, as follows.

\para{Input intervals}
At the outermost mismatch $s$ the occupancy responses in order $X_v=0,1$ are $h_w(A),h_w(B)$ and $h_w(C),h_w(D)$ with $h_w(a)=wa/(1+wa)$, $0<w\le1$. Exclude the mismatching multipliers from $w$. For bare paths of lengths $L,M$ with relative multiplier $z<1$ on the second side (absorbing the larger into $w$), these inputs are
\[
 (A,B)=(u_{L-1},u_{L-2}),\quad(C,D)=z(u_{M-1},u_{M-2}),\qquad
 u_{-1}=0,\ u_0=1,\ u_j=f(u_{j-1}).
\]
The unscaled intervals nest, so scaling down cannot make the endpoints identical. A shared zero requires two paths of length one with unequal maxima. This proves the induction. At a bad source, identical supports would calibrate by the mean (the less likely atom is always the occupied source). Otherwise equal moments require strict interlacing. Nested intervals give different expectations for the quadratic vanishing at the outer endpoints, and disjoint interiors prevent a common mean. Here the scaled interval starts lower. Indeed before scaling one interval contains the other, and scaling decreases its nonzero endpoints. This forces $L\ge2$.
\newpage
\place{3. One charge fixes a numerical signature}{sec3}
\head{3. One charge fixes a numerical signature}
\para{Two quadratic identities}
Allow internal multipliers $q\in(0,1]$ along a path. Its input pair starts at $(1,0)$, applies $t\mapsto f(qt)$ at each internal vertex from $v$ towards $s$, then scales at $s$. Let $g,g'$ be the first-neighbour vacancy messages with $s$ forced vacant (one at distance one). Write $c,b$ for the actual first-neighbour messages on the two sides. Then
\[
 c=g\frac{1+wB}{1+wA},\qquad b=g'\frac{1+wD}{1+wC}.
\]
Indeed admitting occupation at $s$ multiplies the partition function with $X_v=0$ by $1+wA$, and with $X_v=1$ by $1+wB$. Their ratio gives the message. Write $R^2,S^2$ for the positive branch odds in path order. Take $R,S>0$. These are local names in path order for now. Apply the quadratic $(x-h_w(C))(x-h_w(D))$ to both distributions. It has zero expectation on the second, hence on the first. Using $h_w(A)-h_w(C)=w(A-C)/((1+wA)(1+wC))$ and reversing the roles yields
\[
 K=\frac{R^2}{c^2}=-\frac{(A-C)(A-D)}{g^2(B-C)(B-D)},\quad
 H=\frac{S^2}{b^2}=-\frac{(C-A)(C-B)}{(g')^2(D-A)(D-B)} .
\]
Both formulas apply at strict interlacing. At actual degree $N$ the corresponding score lies in $(2^{1-N},2)$. It is the product of the other $N-1$ messages divided by its own, and every message belongs to $[1/2,1)$. Two scores for distinct directions at the same vertex on the same side multiply to the square of the product of all remaining messages.

\para{One charge}
The second path carries $z=u_j$, $j\ge1$. For $M\ge2$ its inward vacancy message at $s$ is at most $2/3$, so after scaling this is at most $4/9$, below the other inward minimum $1/2$. This contradicts equality of the mean at $s$ by the odds formula. Thus $M=1$. Write $l<h'$ for the first input endpoints in increasing order. Then
\[
 H=\frac{(z-l)(h'-z)}{lh'}\le\frac{(h'-l)^2}{4lh'}.
\]
For $L\ge3$ this is at most $1/48$. The widest interval at those lengths is $[1/2,2/3]$. All single charges occur on the smaller-odds side. The longer side has smaller absolute slope to $s$, since its slope is at most $w/((1+w)(2+w))$ and $z>1/2$. Use $V=O/(1+O)^2$ increasing on $(0,1)$.

Here and below, a side means one of the two trees at the branch under comparison. If there are $a$ singles, and $e$ extra neighbours on that smaller side, then $a+e\le4$ and $2d-a+e\le8$, so $d+e\le6$. Thus $H\ge1/32$, forcing $L=2$.
\newpage
\place{4. Classifying directions of cost two}{sec4}
\head{4. Classifying directions of cost two}
\para{Single signature}
For $L=2,M=1$ and an internal multiplier $q$ on the first side, $A=g=1/(1+q), B=1,C=z,D=0$. Substitution gives
\[
 K=\frac{z-A}{A(1-z)},\qquad H=K(1-z)^2,\qquad
 \frac{(R+S)^2}{(1-RS)^2}=K.
\]
For the last equality use $c=A(1+w)/(1+wA)$, $b=1/(1+wz)$, and $c+(1-z)b=1-Kc(1-z)b$. A single has $q=1$, $K=\alpha=u_{j-2}$ with $j\ge2$, $3/5\le z\le2/3$, $1/2\le\alpha\le1$. Thus $2/25\le H=(2z-1)(1-z)\le1/9$. Its degree on the smaller side is at least five, and two singles force at least six by multiplying scores. Its sign, meaning the sign of the common scale $r$, is negative because the paths have opposite parities. The peeled affine factors cancel in the ratio.  Dividing the lesser absolute slope by the greater gives
\[
 \tau=\frac{1/z+w}{(1+w)(2+w)}\ge5/12.
\]

\para{Why two charges can be read}
For a cost-two arm the next reduced branch $y$, if present, must be calibrated. Otherwise it has exactly two outward directions of cost one and no extras there, impossible as the degree there would be three. In this local argument $L\ge3$ for a single is already excluded by $H\le1/48$ at degree three. No outward direction can cost one at a calibrated branch. Inductively a direction of cost two at a calibrated source has identical structure. If both charges continue together beyond $y$, apply induction and bare peeling. Otherwise peel to the first difference. Equal path multipliers on both sides at the same site use both charges and peel off (the $u_j$ are distinct by strict nesting of every second interval). With different multipliers at a single site, nesting rules out equal supports.

The remaining case has one attachment at $s$ and a second attachment strictly inside one of the paths. On the unscaled side the inward message is at least $1/2$. If the internally decorated side is unscaled, again $M=1$ by the $4/9$ test and only one support contains zero. If the scaled path contains both, $M\ge2$. Its maximum input is at most $(2/3)(4/5)=8/15$ for $M\ge3$, and at most $2/3$ for $M=2$. A bare $L\ge3$ has inward message at least $3/5$ whereas the scaled inward message is at most $8/15$ even for $M=2$. Thus $L=2$ (length one has a zero) and the supports differ. This proves the induction. At a bad source we therefore reach a genuine mismatch.
\newpage
\head{4 continued. Two charges on just one side}
Suppose both charges lie on the scaled path. They are either both at the site, with $z$ a product of two path messages or a fork $f^k(u_i u_j)$ for $k,i,j\ge1$, or at distinct positions, with site multiplier $z$ and one internal multiplier $q$, both path messages. A fork has message at most $4/5$, and is never $u_n$. Its input $u_i u_j$ lies strictly between $0$ and $1/2$, so injectivity separates the iterates (also $f$ of a positive input is below one).

\para{Short scaled path, $M=1$}
Only the fork is possible since $z>l\ge1/2$. At $L=2$ the preceding signature applies, $H\le1/8$, and the smaller-odds side is the scaled side since $R/S=c/((1-z)b)>1$. This case cannot coexist with a single. The invariant $(R+S)^2/(1-RS)^2$ would force the same $K$, hence the same $z$, for the fork and a path. At $L\ge3$, $H\le1/48$, impossible without singles (each degree then at most five), and also impossible with one, since both odds would have to exceed $1/48$ by the single ($S^2\ge(2/25)(3/5)^2$).

\para{Longer scaled path}
For $M\ge2$ the scaled inward message including $z$ is at most $8/15$, using $4/5$ times $2/3$ in either order. Thus $L=2$ by the preceding argument. For $M\ge3$, write $x<y$ for the scaled inputs. Their ratio is at most $4/3$. Two internal steps with multipliers $q_1,q_2\le1$ give ratio $1+q_1q_2/(1+q_1+q_2)$ and subsequent steps only contract the ratio. Thus $3/8<x<1/2<y\le8/15$, giving
\[
 K=4\frac{1/2-x}{1-x}\frac{y-1/2}{1-y}<2/35.
\]
This requires degree at least six since $2/35<1/16$. Even with a single it fails since $R^2\le(2/3)^2K< (2/25)(3/5)^2$.

For $M=2$ put $t=g'=1/(1+q)$ (take $q=1$ if both attachments are at $s$). Then
\[
 H=\frac{(1/2-tz)(1-tz)}{t^2(z-1/2)(1-z)}.
\]
At $t=1/2$ this exceeds two. Otherwise $t,z\le2/3$, each either $2/3$ or at most $5/8$. The expression decreases in both on this range. At $(5/8,2/3)$ and $(2/3,5/8)$ it exceeds two. Only $t=z=2/3$ remains, giving $K=1/5,H=5/4$. Its sign is positive, and its second side has larger odds since $b\ge2/3$ and $c\le2/3$.
\newpage
\head{4 continued. One charge in each tree}
\para{Different sites}
By the $4/9$ test $M=1$. At $L=2$ the first path has an internal multiplier $q\le2/3$, giving $A\ge3/5$ and $K\le1/3$. This contradicts the signature if a single is present. Otherwise $H= (z-A)(1-z)/A\le1/27$ (maximize at $A=3/5,z=2/3$), below the degree-five minimum. At $L\ge3$ the first input ratio is at most $4/3$, so $H\le1/48$ and the previous argument applies.

\para{Same site}
Now $z$ is a ratio of path messages in $[3/4,1)$ and both chains are internally bare. For $M=1$, $L=2$ gives $K\ge2$ and $L\ge3$ cannot straddle $z$. For $M=2$, interlacing requires $h'>z\ge3/4$, so $L=2$ and
\[
 H=4\frac{l-z/2}{z-l}\frac{h'-z/2}{h'-z}
 \ge 4\frac{1/2-z/2}{z-1/2}\frac{1-z/2}{1-z}>2 .
\]
For $L=M\ge2$ one has $KH=1/(AB)^2\ge4$, impossible.

For different lengths $\ge2$, let $B_n(t)$ be the absolute slope of the endpoint at activity $0<t\le1$ across $n$ bare steps. Write $D_0=1,D_1=1+t,D_{j+1}=D_j+D_{j-1}$. By multiplying successive slopes $t/D_1$ and $D_{j-2}/D_j$,
\[
 B_n(t)=t/(D_nD_{n-1}),\qquad B_{n+1}(t)/B_n(t)\le2/5\quad(n\ge2).
\]
Here $D_{n-2}\ge D_{n-1}/2$. The affine $D_j$ have slopes at most their constant terms, so $B_n$ increases by differentiation, and $B_n/t$ decreases.
If $L<M$, the longer-to-shorter slope ratio is at most $2/5$. If $L>M$, then $M\ge3$, so both inward messages are in $[3/5,2/3]$. Equality of means forces $z\ge9/10$, hence the ratio is at most $4/9$. The shorter side has smaller odds and degree at least five. Indeed $V_{\rm short}/V_{\rm long}$ is the square of that slope ratio. The short-side variance is at most $(4/9)^2/4$, below $16/289$ at degree at most four. For equal parities the ratio is at most $(2/5)^2(4/3)$ and the variance below $32/1089$, impossible at degree at most five. All these comparisons are at a bad branch, so only the signatures compatible across directions may coexist.
\newpage
\place{5. Putting the directions together}{sec5}
\head{5. Putting the directions together}
\para{At least one single}
Any direction of cost two would have to come from the unequal lengths with both attachments at the same site in section 4. The smaller side then pays one for each single, one for this direction and one per extra neighbour. Hence $a+e\le3$ and $2d-a+e\le8$, giving $d+e\le5$. This forces degree exactly five. The case $L<M$ is inconsistent with $\tau\ge5/12$. If $L>M$, the short arm has length at least three so sends a message at least $3/5$ into the smaller-odds branch.

Test the single on that same side. Its other four messages multiply to
\[
 Hb\ge(3/5)(1/2)^3=3/40.
\]
So $b\ge27/40$. Since $b=1/(1+wz)$ with the single's $z\ge3/5$, this gives $w\le65/81<5/6$. But then
\[
 \tau\ge\frac{3/2+5/6}{(1+5/6)(2+5/6)}=84/187>4/9,
\]
another contradiction. The ratio function used here decreases in $w$. Thus all nonsingles cost at least three. We obtain
\[
 a+e\le4,\qquad 3d-2a+e\le8,\qquad d+e\ge5 .
\]
The first two force $d+e\le5$, excluding two or more singles. For $a=1$, $3d-2+e\ge9$, impossible.

\para{No single}
Then $2d+e\le8$ on either side, so both degrees are at most five. At least one direction has cost two since $3d>8$. A positive sign (slopes of the same sign) leaves only the same-length two-step case with $K=1/5,H=5/4$. It forces degree at least four on the smaller side, using at least one extra neighbour when $d=3$. Thus there are at least two directions of cost two (for $d=4$ all four are). The product of their scores on the larger side would exceed one, impossible.

With negative sign the only remaining types are the short scaled fork ($M=1,L=2$) or unequal lengths at a common site. Each requires degree at least five and uses at least one hidden leaf on the smaller side. Hence $d=3,e=2$ there, and all directions cost two. This uses at least $3+2=5$ hidden leaves on the smaller side. The fork score is at most $1/8$, strictly below the degree-four minimum since the message is below one. The unequal-length case was bounded by variance. This contradiction proves calibration everywhere, hence the four-leaf guarantee.

\para{A caution}
The bound $4/9$ used in several steps came from two short paths or from comparing slopes. The common exterior message $w$ need not be at most $2/3$. It may come from a highly branching observed tree. The example exploits precisely this freedom.
\newpage
\place{6. Choosing the example by its messages}{sec6}
\head{6. Choosing the example by its messages}
Return to Figure 1. Let $s$ be the predecessor of a group root $y$ on the path from the centre $v=o$. Given $X_s$, the conditional law of the six labels is the same in the two candidates. The message from $y$ to its parent, written $m_{sy}$, is
\[
 w=f\bigl((4/5)(2/3)(1/2)^3\bigr)=15/16 .
\]
The comparison ends at $s$, not at the observed leaves. In $U$ it has a side path of three vertices, hence multiplier $3/5$. In $T$ there is one internal vertex between $v$ and $s$. The extra products at $v$ are $188/248=47/62$ and $1/8$ respectively.

\para{How the numbers arise}
Use three cost-one directions, $j=3$, $\alpha=1/2$, $z=3/5$. Their messages are $c=(1+w)/(2+w)$ and $b=1/(1+wz)$. The extra products must be $\alpha/c$ and $(2/25)/b$ by the signature. Three single leaves at the second centre force $(2/25)(1+3w/5)=1/8$. This gives $w=15/16$, $c=31/47$ and $b=16/25$. Both required products have small exact realizations. The choice of exterior is essential here.

\place{7. Why the budget matters}{sec7}
\head{7. Why the budget matters}
For $Y=\E[X_s\mid X_v]$ the two rows are
\[
\begin{array}{c|ccccc}
 & O_v& Y(0)&Y(1)&\E Y&\E Y^2\\\hline
 T&961/4418&15/47&15/31&625/1793&225/1793\\
 U&512/15625&9/25&0&625/1793&225/1793
\end{array}
\]
For an event in a group, its conditional probability given $X_v$ is the same affine function of $Y$ in either tree. The arms are independent given $v$. Thus any event on up to two whole copies agrees. But $\E Y^3$ is $122625/2612401$ versus $81/1793$. Since every leaf has nonzero slope from $s$, all $6^3$ cross triples disagree.

\para{All singles necessarily cost at least six on one side}
Suppose there are only cost-one directions at some bad branch and both budgets are at most five. Every single is on the smaller-odds side by the same slope argument. Its degree is at most five since every neighbour consumes a hidden leaf there. Then $H\ge1/16$ forces $L=2$ as before. Two such directions require degree at least six, a contradiction. This restriction applies to any number of copies and any choice of exteriors. It does not settle mixed costs.

\para{Transition to five}
We now allow \emph{each} candidate five hidden leaves. First we must justify which single signatures survive at the increased degree. In particular the preceding all-single argument used the smaller-side degree bound only in that special situation. The general bound is initially seven.
\newpage
\place{8. Five leaves. A single bad point at most}{sec8}
\head{8. Five leaves. A single bad point at most}
\para{Claim}
With each budget at most five, any failure of the conclusion has exactly one bad point. Begin by extending the single-charge analysis. With $a$ singles, $e$ extra neighbours in the smaller-odds tree $U$, we have $a+e\le5$ and $2d-a+e\le10$, hence $d+e\le7$. For $L\ge4$ the ratio of the inputs is at most $10/9$ by nesting, so $H\le1/360$ is impossible.

\para{The three-edge residual}
For $L=3$ the unscaled inputs are $2/3,1/2$ and $g=2/3$. Section 3 gives exactly
\[
 K=3\frac{2/3-z}{z-1/2},\qquad H=3(z-1/2)(2/3-z).
\]
At $z=5/8$, $K=1$, but $H=1/64$ is impossible even at degree seven since the smaller-side score is \emph{strictly} above $1/64$ by its own message being below one. Otherwise interlacing and the path recurrence give $z\le13/21$, so $K\ge6/5$. The other larger-side messages must multiply to $Kc\ge(6/5)(3/5)=18/25$.

Now $H\le1/48$ forces $d+e=7$. All singles must have length three on the larger side $T$, since length two would have opposite sign. Two are impossible since $1/48^2<1/32^2$, the latter being the degree-seven product bound. Thus $a=1$ and $d=3$ or $4$. At $d=3$ the remaining costs are two and at most three. At $d=4$ all remaining costs are two.

\para{A short direction}
For any remaining cost $h\le3$ the next reduced endpoint is calibrated or labelled. A bad one would have at least two outward directions and at most three charges including extras. One single is necessary, but its required degree of at least five would cost at least four charges. The path in $T$ cannot have length one. Indeed if $y$ is adjacent to $v$, then $|\beta_{vy}|=p_y/(1-p_v)>p_y$. At distance at least two, let $z$ precede $y$. The last edge has absolute slope $p_y/(1-p_z)$ and the preceding product is at most $1/2$. Thus $|\beta_{vy}|<p_y$. Both sides have the same $p_y$ and the same $V_v\beta_{vy}^2$ by section 2. The larger variance requires the smaller absolute slope, a contradiction. Two length-one paths calibrate by their common zero response and equal moments.

\newpage
\head{8 continued. Bounding the first message}
At most $h-1$ charges are spent at the first internal vertex in $T$. If all $h$ were spent there, every step beyond it would match and peel away, giving the same length-one impossibility at this vertex. If the opposite peeling had already reached the source, variance would detect this by section 2. The first vertex has at most $h$ children, including the continuing chain. Hence its message is at most $1/(1+2^{-h})$. At $d=3$ the product in question is at most $(4/5)(8/9)$, at $d=4$ at most $(4/5)^3$, both below $18/25$. This excludes length three. Every single therefore has the length-two signature of section 4.

The argument also shows that at a unique bad branch any arm with at most one charge in $T$ sends a message at most $4/5$ there, regardless of charges in $U$. At a unique bad vertex every next reduced vertex is calibrated or observed. Only the impossibility of adjacency to the calibrated or labelled endpoint is needed for this last assertion.

\para{A cross ratio}
When the signs disagree between candidates, for every peeled arm with inputs as in section 3 one has
\[
 \left|\frac{(A-C)(B-D)}{(A-D)(B-C)}\right|=\frac{(R+S)^2}{(1-RS)^2}.
\]
Indeed $h_w$ preserves cross ratios, and after common centering and scaling the two ordered response pairs are $(R,-1/R)$ and $(-S,1/S)$ up to simultaneous reversal of sign. This identity does not require one of the paths to have length one.

\para{Singles and doubles are incompatible}
In the presence of a single, section 4 excludes all doubles except unequal internal bare chains with one attachment on each side at the same site. Here $L>M\ge3$, since the other ordering gives ratio at most $2/5$. If $M\ge4$, both inward messages lie in $[3/5,5/8]$ by iterating $f$ three times from $[1/2,1]$. Hence $z\ge24/25$, making the ratio strictly less than $(2/5)(25/24)=5/12$ (strict since the longer slope grows sublinearly in activity). A length gap of at least two is likewise impossible.

For $L=4,M=3$, $z>9/10$ by strict interlacing. For $z\ge24/25$ the slope ratio is strictly less than $(2/5)/z\le5/12$, by the same sublinearity since $z<1$. A ratio $u_i/u_j$ in $(9/10,24/25)$ belongs to $[12/13,15/16]$. The denominator must be $2/3$, and the numerator is then between $8/13$ and $5/8$. Substituting $(A,B,C,D)=(3/5,2/3,2z/3,z/2)$ gives cross ratio at most $19/21<1$. Indeed $(2z/3-3/5)/(2/3-2z/3)$ and $(2/3-z/2)/(3/5-z/2)$ both increase. Thus the single's $\alpha$ cannot be one. Its $z$ is at most $5/8$, so $\tau\ge13/30$. Yet the unequal chains have ratio strictly below $(2/5)(13/12)=13/30$.
\newpage
\head{8 continued. Two distant defects cannot balance}
\para{Charging the ends}
Suppose there are at least two bad branches. At any end of their spanning subtree, count the $d-1$ directions away from the other bad branches and all extras there. These charges at different ends are disjoint. They sum to at least five per end, with equality only for $d-1$ singles and $6-d$ extras in the smaller-odds tree.

Indeed with two or more outward singles the degree there is at least six, giving the bound and equality condition. One outward single forces degree at least five and all remaining outward costs at least three, giving at least six charges. With no outward singles, one double requires degree at least four on one side (section 4), costing at least six altogether. With two or more doubles, degree at least five is necessary, so the count is at least $2(d-1)+\max(0,5-d)\ge6$. At degrees at most four only the positive same-length case remains, which cannot repeat. With no doubles and no singles the cost is at least six.

Thus there are exactly two ends. Each spends all five hidden leaves of one candidate, and their smaller-odds orientations are opposite. No other charges remain. At an end let $a=d-1$ and $P$ be the product of the $5-a$ extra path messages. The singles have common $z,w,c,b$ by their signature and the branch odds. The messages $m,n$ in the connecting direction, on the larger and smaller sides respectively, satisfy
\[
 m=\alpha c^{2-a},\qquad n=H b^{2-a}/P.
\]
Here $H=\alpha/(2+\alpha)^2$, since $z=(1+\alpha)/(2+\alpha)$. In particular $a\le3$ since $\alpha\ge1/2$ and $c<2/3$.

\para{Adjacent ends in the reduced tree}
If $a=2$, $m=\alpha$ is a path message. But $m=f^l(b_*^{a_*}P_*)$ for the actual length $l\ge1$ to the other end (starred data). Its starting argument is positive and at most $(2/3)^2<1/2$, impossible by injectivity. Here $5-a_*\ge2$ extra paths suffice. We use only $b_*<1$. Otherwise both ends have $a=3$. At either end $m=\alpha/c>3/4$, so the actual length is one on that side. It is one on both by opposite orientations. Then $n=f(c_*^3)>3/5$. But $\alpha<c<2/3$ forces $\alpha\le5/8$, and
\[
 n\le4H/b\le4\frac{5/8}{(2+5/8)^2}\left(1+\frac{1+5/8}{2+5/8}\right)<3/5 .
\]
Both bounding factors increase in $\alpha$. This argument does not assume the actual connecting lengths coincide in advance.
\newpage
\head{8 continued. A calibrated point between the ends}
Let $y$ be the next reduced point toward the opposite end. If it is not an end, it is calibrated, since it has an outward side with no charges. The two chains to $y$ are bare, of lengths $L,M$ from the larger and smaller sides. Their endpoint activities $t,t'$ may differ due to the rest of the tree. Matching endpoint means gives $t/t'$ equal to the ratio of the smaller-side inward message to the larger-side one. The ratio $B_L(t)/B_M(t')$ must be $\tau<1$ with opposite path parities.

\para{Orientation}
One needs $L>M$. If $L<M$, $t/t'>1/2$ by the message bounds and $B_M(t')/B_L(t')\le1/2$ by the bare slope formula. Equality of lengths violates parity. Thus $m\le2/3$ and $a=2$. In particular $m=f^L(t)=\alpha$ forces $t=u_k$ for some $k\ge1$ by injectivity and $0<t<1$. Hence $t\ge1/2$ and $\alpha\le5/8$ (since $L\ge2$), so $\tau\ge13/30$.

If $M\ge2$ and $t'\ge t$, the slope ratio is at most $2/5$. If $t'<t$ use section 4 to exclude $M=2$ with relative multiplier $z=t'/t$ (the displayed $H>2$ used only $z<1$). For $M\ge4$ the ratio is at most $5/12$ as before, and for $M=3$ it is at most
\[
 \frac{10}{9}\frac{2+t}{5+3t}\le\frac{50}{117}<13/30
\]
since $t'/t\ge9/10$. Thus $M=1$. For $L\ge4$, use $t'/t>1/2$ and $B_4(t)/B_1(t)\le(1/2)(2/5)^2$ to exclude that case too.

\para{The last equation}
At $L=2,M=1$ strict interlacing forces $t'/t<1$ and the signature identifies the same $z$. The inward first message is the same on each of the longer paths because it is fixed by $R^2$ and $K=\alpha$. The shorter messages coincide by $S^2$ and $H$. Thus $c=m=\alpha$, $n=b$, $t=w=(2\alpha-1)/(1-\alpha)$. Consequently
\[
 P=H/b=\frac{\alpha(1+\alpha^2)}{(1-\alpha)(2+\alpha)^3}.
\]
This is less than $3/20$ by the preceding estimate. A product of three path messages below $3/20$ can only equal $1/8$. But this gives $\alpha^4+13\alpha^3+6\alpha^2+4\alpha-8=0$, impossible for rational $0<\alpha<1$ by the rational root theorem. This proves the claim.
\newpage
\place{9. The five-leaf defect must be trivalent}{sec9}
\head{9. The five-leaf defect must be trivalent}
Suppose calibration fails and let $v$ be the unique bad branch. Every reduced branch farther out is calibrated. An adjacent label at $v$ would calibrate it too. Its conditional occupation response $Y$ takes values $0,1/2$, so $\E[Y(1/2-Y)]=0$ on both sides. As $0\le Y\le1/2$, both supports coincide. We first exclude $d\ge4$ with singles. The simultaneous equations give $a\le3$ by $\alpha c^2\le c^a$. Since no double is compatible,
\[
 3d-2a+e\le10,\qquad a+e\le5 .
\]
With $d\ge4$ the degree requirements $d+e\ge5$ ($\ge6$ for two singles) leave only $d=4,e=2,a=2$ or $3$. The inequalities here and below are only necessary. Choose one remaining direction bare of hidden leaves in the smaller-odds tree $U$. Such a direction exists since at most $5-e-a$ leaves remain there. For $a=2$ both nonsingles cost exactly three.

\para{Reading the bare side}
Move toward $v$ from the next reduced vertex as before, peeling all identical steps. At the first discrepancy compare paths of lengths $L$ in $T$ (larger odds) and $M$ in $U$, with effective site activities $t,t'$. These include the actual exterior products. The second path is internally bare, the first may have internal multipliers $q_i$. The slope ratio must be $\tau\in[5/12,5/6)$, with opposite signs. Always $1/2<t/t'<2$ by the inward messages. Thus $L=1$ is impossible (compare $B_1(t)$ with $B_M(t')$). For $M=1$ interlacing requires $t>t'$ since the smaller-side support starts at zero.

An increase $t>t'$ can occur only at a calibrated next branch with at least one changed outward message. Such a child direction costs at least three by section 4. Moreover $t'\le2/3$. Otherwise every outgoing message is above $2/3$ in $U$, forcing direct adjacency to the next reduced vertices there. Those edge tables are calibrated. Their zero joint occupancy forces adjacency also in $T$ (any two nonadjacent vertices form an independent set), so the messages conditioned on a vacant parent match. Any additional hidden neighbours in $T$ can only reduce $t$.

\para{Slope attenuation}
A length-$L$ path with internal multipliers has absolute slope between $B_L(t)\prod q_i$ and $B_L(t)$. Indeed, subtracting the two endpoint occupation probabilities gives the product of activities divided by the two path partition functions with starting state fixed, by the determinant of successive binary transfers (write the table as in section 13). Reducing a multiplier to $q_i$ gives the stated lower factor by monotonicity of both denominators. The upper bound follows because the logarithmic derivative in that multiplier is one minus the two conditional occupation probabilities there, each at most $1/2$.
\newpage
\head{9 continued. Finishing the single-charge case}
\para{Two singles}
All three charges in the chosen direction lie on the larger side, since this direction was chosen bare in $U$. First, a direction with a calibrated source, a bare opposite side and at most three charges has identical structure, provided all reduced branches farther out are calibrated. This holds away from the unique bad point. Induct on the number of labels outward. At the next branch all outward messages match by induction. Peel to the first attachment. The decorated chain has a site factor $z<1$ and at most two internal charges. Ordered response equality forces the same parity, and the decorated chain must be shorter by slope monotonicity. It cannot have length one by the zero endpoint. So the bare length is at least four, and $z\ge3/5$ by inward means. In fact $z\ge(3/5)/(8/9)=27/40$ since at the last internal vertex the vacancy is at most $8/9$. But $z\prod q_i\ge27/160>(2/5)^2$, contradicting slope equality. This proves the assertion.

Thus in the two-single case all outward directions at the calibrated endpoint match. Peeling gives $t/t'=z<1$ at an attachment. We must have $2\le L<M$ and $M\ge3$. Length one is excluded on both sides, opposite signs exclude equality, and $L>M\ge2$ gives ratio at most $2/5$ by slope attenuation. Now $z\ge27/40>2/3$ by the same bound, requiring two site charges. At most one internal charge remains. Then $z\ge(3/5)/(4/5)=3/4$ and the slope ratio is at least $(3/4)(1/2)/(2/5)=15/16$, impossible.
\newpage
\head{9 continued. Three singles and the first double bound}
\para{Three singles}
Let $m,n$ be the two messages from the remaining direction into $v$. Then
\[
 m\ge\alpha/c>3/4,\qquad n\le4H/b<3/5
\]
as in section 8 ($\alpha<c$). For $M\ge3$ the bare message is at least $3/5$. For $M=1$ the inequality $t>t'$ gives $t'\le2/3$ and again $n\ge3/5$. For $M=2$, necessarily $L\ge3$ by parity and nonadjacency and $t/t'\le4/3$. With $L\ge5$ this gives slope ratio at most $(4/3)(2/5)^3$, impossible. At $L=3$, $m>3/4$ forces the first multiplier $q_1<2/3$ (the next message is at least $1/2$). By monotonicity, set the second multiplier to one to bound the slope above. Relative to the bare slope the first multiplier then contributes
\[
 \frac{q_1(1+u)}{1+q_1u}\le\frac{10}{13},
\]
where $u\le2/3$ is the second vertex's vacancy message. Indeed only the first transition changes. The ratio is at most $(10/13)(4/3)(2/5)<5/12$.

\para{No singles, $d\ge4$}
Then either side has degree at most six and at least two directions are doubles. We record a sharper bound for unequal internally bare lengths with one charge on either side at the same site. The smaller-odds side is the shorter one, of length $n$. A gap of two or more gives variance at most $(16/75)^2/4<64/4225$, impossible at degree at most six. For a gap of one, write $g=u_{n-1}$, and $\rho$ for the ratio of longer to shorter input interval widths including site multipliers. Then
\[
 \begin{array}{c|ccc}
 n&2&3&\ge4\\\hline
 g\text{ at least}&1/2&2/3&3/5\\
 \rho\text{ at most}&1/3&4/9&(5/13)(25/24)
 \end{array}
\]
Indeed for $n=2$ the shorter side must have the larger multiplier. Consecutive bare widths have ratio $u_{n-1}u_n=1-u_n$, at most $5/13$ for $n\ge4$. For $n=3$ and $n\ge4$ apply the inward message ratios from section 8.
\newpage
\head{9 continued. Comparing the scores}
Normalize the short interval to $[0,1]$ with the input for $X_v=0$ at zero. The longer path's narrower interval straddles one endpoint. If it straddles zero, with arms $r,s>0$ outside and inside, $r+s=\rho$, the short score multiplied by $g^2$ equals
\[
        \frac{rs}{(1+r)(1-s)}<g^2/8 .
\]
Indeed with $k=8/g_{\min}^2$ the difference $(1+r)(1-s)-krs$ as a quadratic in $s$ has positive leading coefficient and discriminant $(1+k)^2\rho^2-4k<0$ in each column. Straddling one instead gives the reciprocal for the reflected configuration, so the short score would exceed two. Thus the short score is below $1/8$.

\para{The remaining doubles}
For $M\ge3$ with both charges on the scaled path refine section 4. If one is internal, only the last internal position can give $y>1/2$, and then $z=2/3$ is forced by $z/(1+q/2)>1/2$. For $q\ge3/5$ we have $y\le20/39$ so $K\le2/95$. Otherwise $q=1/2$, hence $x\ge4/9$ and $K\le1/35<1/32$. With both at the site one needs $z>3/4$. Except for $z=4/5$, a fork gives $z\le10/13$ by its path inputs. Then $y\le20/39$ gives $K\le2/95$. For $z=4/5$, lengths at least five give $y\le1/2$, and length four gives $x=12/25$ and $K<1/32$. Only length three survives, giving $K=1/21$, $H=7/12$. Its first side is the smaller one by the message bounds. The case $M=1,L\ge3$ has $H\le1/48$, impossible.

\para{Assembly}
Positive sign allows only $H=5/4$, which cannot repeat. With negative sign every possible double now has smaller-side score at most $1/8$. Two force degree at least six there (at degree five the product of the remaining three messages is strictly above $1/8$ since at least one remaining direction is labelled and cannot be an adjacent bare label at a bad branch). Thus $d=4$, with two extras and four doubles, since $d\ge5$ leaves no extras when $2d\le10$. At least one double is bare on the smaller side, hence the $1/21,7/12$ case. In every surviving double the larger side has length at least two with first message at most $2/3$, except potentially the different-site $L=2$ case. That case uses one leaf on the smaller side and has $H\le1/27$, so paired with $1/21$ it contradicts the degree-six product minimum $1/256$. Thus the other three larger-side messages multiply to at most $(2/3)^3$, yet must equal $(7/12)b\ge(7/12)(3/5)$. This proves trivalence.
\newpage

%% file: Width.tex
\place{10. Comparing the response widths}{width}
\head{10. Two singles at a trivalent branch}
Use $T$ for the side with larger centre odds and $U$ for the other. Lengths count edges. Suppose two of the directions are singles. Three are impossible by section 7. Both singles have the same signature by sections 4 and 8, with the same $z$ there and the same first messages $c,b$ in $T,U$. Indeed $K$ determines $z$, and then the odds determine both messages. From now on $z$ denotes a new ratio, at the end of the third direction.

\para{The available leaves}
In $U$ the degree is at least six. Thus it spends its remaining three leaves in three extra paths at the centre. Write $P,Q$ for the extra products in $T,U$. Let $m,n$ be the third direction's first messages. Cancelling the two single messages from the odds yields
\[
  R^2=\alpha c^2,\qquad S^2=\alpha b^2/(2+\alpha)^2,\qquad
  mP=\alpha,\qquad nQ=H=\frac{\alpha}{(2+\alpha)^2}.
\]
The single gives $3/5\le b<1$. Since $\alpha<1$ is a path message, the possibilities are
\[
 \boxed{\quad\alpha=1/2,\qquad 3/5\le\alpha\le5/8,\qquad
                  \alpha=2/3.\quad}
\]
In particular the isolated last value occurs in the local signature with $j=4$. It cannot be discarded by bounding $m$.

\para{Use the actual next reduced point}
Denote it by $y$. Its mean and the first two moments of its response to the centre agree, by sections 1--2 and 8. The path in $U$ is bare, of length $M$, and the path in $T$ has length $L$. Write $t',t$ for the products of all messages emanating beyond $y$ in $U,T$ respectively (both one at a label). Set $z=t/t'$. Thus $n=f^M(t')$. The signs of the slopes in the two trees are opposite, as on a single. Hence $L,M$ have opposite parity. Also $L\ne1$. Indeed a length-one response in $T$ has absolute slope $p_y/(1-p_v^T)>p_y$. Across two or more edges in $U$ the absolute slope is at most $p_y$, since the final factor is at most twice $p_y$ by conditioning on a vacant neighbour, and an earlier factor is at most $1/2$. This contradicts the slope ratio $\tau<1$.

Count the leaves of $T$ at the centre, in the path interior and at or beyond $y$ separately. Their total is at most five. If the last region uses at most three, its labelled directions have matching messages by the calibrated one-sided argument in section 9. Then $z$ is precisely a product of hidden-only messages at $y$. Thus $z>1$ would require at least four leaves there. We will use $z\le1$ only after justifying it.

\newpage
\head{10 continued. The four possible bare lengths}
Every positive-length path message $u_i$ is $1/2,3/5,5/8,2/3$ or in $[8/13,13/21]$. This follows by listing the first six values and using invariance under $f$. For $M\ge5$ we have $8/13\le n<5/8$ by iterating on $(0,1]$. This interval is impossible.
\begin{itemize}
\item For $\alpha=1/2$, $Q=1/8$ gives $n=16/25$ and the next possible product $Q\ge3/20$ gives $n\le8/15$.
\item For $3/5\le\alpha\le5/8$, $Q=1/8$ gives $n>2/3$, whereas $Q\ge3/20$ gives $n\le (20/3)(5/8)/(2+5/8)^2<8/13$.
\item For $\alpha=2/3$, $H=3/32$. In the proposed interval $3/20<Q<2/13$. But two factors above $1/2$ give $Q\ge9/50$, and otherwise $4Q$ is a path value in the gap $(3/5,8/13)$.
\end{itemize}
Thus $1\le M\le4$. Put $C=u_{M-1},D=u_{M-2}$, so $n=C(1+t'D)/(1+t'C)$. Write $A,B$ for the two inputs in $T$, multiplied by $z$, so the four responses use the same function $h_{t'}$. A leaf at $y$ is allowed, in particular when $M=3$.

\para{Undo the common transform}
The pairs of responses, after subtracting the common mean and dividing by the common positive standard deviation, are $(R,-1/R)$ and $(-S,1/S)$ up to simultaneous reversal of sign. Interpolation of the first pair from the second uses ratios of second weight to first weight
\[
   S\frac{R+S}{1-RS}=S\sqrt\alpha,\qquad
   -S\frac{1-RS}{R+S}=-S/\sqrt\alpha,
\]
by the single signature. For instance, to represent $R$ as an affine combination of $-S$ and $1/S$ the weight ratio is $(R+S)/(1/S-R)$. Inverting $h_{t'}$ multiplies each ratio by $(1+t'C)/(1+t'D)=C/n$. Therefore
\[
 k=\frac{bC}{(2+\alpha)n},\qquad
 A=\frac{C+\alpha kD}{1+\alpha k},\quad B=\frac{C-kD}{1-k}.
\]
Here $k$ is local to this calculation. We have $k<1$ since $C/n\le2$, and $kD/C<1$ since $B>0$.

\para{Relative width}
Let $\eta$ be the larger input divided by the smaller, minus one. For $d=D/C$,
\[
 \eta=\begin{cases}
 k(1+\alpha)(1-d)/[(1-k)(1+\alpha kd)] & d<1,\\
 k(1+\alpha)(d-1)/[(1+\alpha k)(1-kd)] & d>1 .
 \end{cases}
\]
Each expression increases in $k$ and $\alpha$ on the allowed interval. For the first expression, the $\alpha$-derivative has the sign of $1-kd$. For the second it has the sign of $1-k$. The $k$-derivatives have positive numerators after clearing denominators.
\newpage
\head{10 continued. Width as an obstruction}
The scaling $z$ cancels from $\eta$. The unscaled input pair is the pair of row ratios $b_0/a_0,d_0/c_0$ of the transfer table
\[
 W=\begin{pmatrix}a_0&b_0\\c_0&d_0\end{pmatrix}
 =J\operatorname{diag}(1,q_1)J\cdots\operatorname{diag}(1,q_{L-1})J,
 \qquad J=\begin{pmatrix}1&1\\1&0\end{pmatrix}.
\]
The endpoints are unweighted. Thus
$\eta=|\det W|/\min(a_0d_0,b_0c_0)$. The determinant has absolute value $\prod q_i$ and fixed sign. Each entry as a function of one $q$ has form $a+bq$ with $0\le b\le a$ by deleting that vertex from each set containing it. This deletion preserves both endpoint states. Thus width increases weakly with $q$, since the derivative of $q/((a+bq)(c+dq))$ has the sign of $ac-bdq^2$. The bare maxima for $L=2,3,4,5$ are $1,1/3,1/9,1/24$ and decrease thereafter by nesting.

\para{Exact cuts}
The following lower bounds on the necessary width come from the two formulas above. The last column is the largest width of the excluded lengths with the required parity.
\begin{center}
\begin{tabular}{cccccc}
\toprule
$M$ & $(C,D)$ & lower $(\alpha,k)$ & lower $\eta$ & excluded $L$ & cap\\\midrule
1 & $(1,0)$ & $(1/2,3/10)$ & $9/14$ & even $\ge4$ & $1/9$\\
2 & $(1/2,1)$ & $(1/2,27/160)$ & $6480/18391$ & odd $\ge3$ & $1/3$\\
3 & $(2/3,1/2)$ & $(1/2,1/4)$ & $4/35$ & even $\ge4$ & $1/9$\\
3 & $(2/3,1/2)$ & $(3/5,6/25)$ & $600/5263$ & even $\ge4$ & $1/9$\\
4 & $(3/5,2/3)$ & $(3/5,27/125)$ & $300/6707$ & odd $\ge5$ & $1/24$\\
\bottomrule
\end{tabular}
\end{center}
Indeed $n\le8H\le3/4$ for $M=1$, and $n\le2/3$ for $M=2$. These are used in $k=bC/((2+\alpha)n)$. At $M=3$,
$n=(2+t')/(3+2t')\in[3/5,2/3)$, including $t'=1$. Here $\alpha=1/2$ gives $n=16/25$, and otherwise $Q\ge3/20$ gives $n\le5/8$. At $M=4$ we have $3/5<n\le5/8$, which excludes $\alpha=1/2$ since that value gives $n=16/25$ or $n\le8/15$. In all rows use $b\ge3/5$. Only $(M,L)=(1,2),(3,2),(4,3)$ remain.

\para{Costs}
Here we count products of hidden-only attachments. Such a multiplier below one consumes at least one hidden leaf. With one it is a path message. With two it is either two path factors or a single fork of value in $(1/2,4/5]$, since the terminal branches have product at least $1/4$. With at most $i$ leaves a product is at least $2^{-i}$. In particular a cost-two factor can exceed $2/3$.
\newpage
\head{10 continued. Two-step decorated paths}
For $L=2$ with internal factor $q$, we have $B=z,\ \eta=q,\ m=f(q/(1+t))$.

\para{Case $M=1$}
Here $B=1/(1-k)\ge10/7$. So $z>1$ consumes at least four leaves beyond the interior. If $q<1$, this gives $q\le2/3,P=1$. But $t=z(1/n-1)\ge10/21$ then implies $q/(1+t)<1/2$, so $m>2/3$, impossible. If $q=1$, then $m=f^2(t)\le2/3$. Now $P<1$ would force $P\le2/3$ and $m\ge3/4$. Thus $P=1$.

Setting $\eta=1$ gives $k=1/(2+\alpha)$, $n=b$ and $z=(2+\alpha)/(1+\alpha)$. Solving $m=\alpha$ for $t$ and using $n=f(t/z)$ gives
\[
   Q=\frac{\alpha(1+\alpha^2)}{(1-\alpha)(2+\alpha)^3}.
\]
At $\alpha=2/3$ this is $39/256$, strictly between $3/20$ and $2/13$, where there is no product of three path values. Otherwise $\alpha\le5/8$ and the increasing expression is below $3/20$. Thus $Q=1/8$, giving
$\alpha^4+13\alpha^3+6\alpha^2+4\alpha-8=0$.
The rational root theorem excludes $0<\alpha<1$.

\para{Case $M=3$}
We claim $q<1/4$. At $\alpha=1/2$ use $n=16/25$, and at $\alpha=2/3$ use $n\ge3/5$. In both cases $k\le5/12$, giving $q\le50/203$. In the middle range $H=nQ\ge9/100$ excludes $\alpha\le8/13$. The path recurrence then gives $\alpha\ge21/34$ (list the next two iterates and use the invariant interval $[21/34,13/21]$). Therefore
\[
  k\le(10/9)/(2+21/34)=340/801,\qquad
  q\le\eta(5/8,340/801)=22695/90817<1/4 .
\]
Here the two arguments of $\eta$ denote $\alpha,k$ with $d=3/4$. The endpoint bound $5/12$ has not been imposed on the middle range.

Thus the interior needs at least three leaves and the endpoint uses at most two. Consequently $z$ is a hidden-only product. But $2/3<B<1$ since $B=(2/3-k/2)/(1-k)$ and $0<k<2/3$, requiring two leaves there as well. Hence $P=1$, in conflict with $m>4/5$.

\para{Remaining range}
At $M=4$ the relation $nQ=H$ will again split the argument at $\alpha=2/3$. Unlike the preceding case, the same width bound does not suffice to finish both ranges without using the possible products.
\newpage
\head{10 continued. The three-step path}
Let $M=4,L=3$. Let $q,r$ be the two internal factors in order from the centre. By multiplication,
\[
  z=B(1+r),\quad \eta=A/B-1=\frac{qr}{1+q+r},\quad
  q=(P/\alpha-1)\bigl(1+r/(1+t)\bigr).
\]
Here $C=3/5,D=2/3$ and $k=bC/((2+\alpha)n)$. Since $\alpha\ge3/5$ and $k<5/13$, $11/20<B<3/5,\ A<5/8$, so $\eta<3/22$. With at most one internal leaf the width would be at least $1/5$. Thus $z$ is a hidden-only product and $z\le1$.

If $z=1$ then $B=1/(1+r)$ gives $2/3<r<9/11$, costing at least two, and $q<1/2$ by the width bound, also costing two. At $P=1$ the formula gives $q\ge1/2$. At $P<1$ the one remaining leaf gives $P\le2/3$ and $q<2/9$, requiring three. Hence $z<1$ and $y$ is a branch, so $0<t'<1$.

\para{The isolated case $\alpha=2/3$}
We have $n=(3+2t')/(5+3t')\in(3/5,5/8)$. Since $H=3/32$, $3/20<Q<5/32$. This forces $4Q$ to be a path value strictly between $3/5$ and $5/8$, thus in $[8/13,13/21]$. Hence
\[
 63/104\le n\le39/64,\qquad 3/19\le t'\le3/11 .
\]
Now $k<3/8$ gives $A\le46/75,\ B\ge14/25,\ \eta\le2/21$. We have $r<1$ since $B>1/2$. If $P<1$, positivity of $q$ requires $P>2/3$, consuming at least two leaves. The last direction costs at least three by the incompatibility with doubles. Thus $P\le4/5$ and $q\le2/5$. This uses two more leaves as well as one each at $r,z$, too many.

So $P=1$ and $q=(1+r/(1+t))/2\in(1/2,1)$. The width bound gives $r<1/2$. If $r<1/5$ it costs three, leaving one each for $q,z$. Then $q\ge3/5$ forces $r=(2q-1)(1+t)>1/5$. Consequently $z\ge(14/25)(6/5)>2/3$. The only allocation to $q,r,z$ is $1,2,2$. Thus $z\le4/5$ and $1/12<t=zt'<1/4$. The two-leaf factor $r<1/2$ must be two paths, so $r=1/4$ or $r\ge3/10$. The first gives $3/5<q<8/13$, a path gap. The second gives $q>31/50$, and $\eta>31/320>2/21$. Both fail.
\newpage
\head{10 continued. Completing the expenditure argument}
\para{The remaining case $3/5\le\alpha\le5/8$}
We must have $Q=3/20$, since $Q=1/8$ is too small and $Q<(5/3)(5/8)/(2+5/8)^2<2/13$. Again $\alpha\ge21/34$ and $n\le(20/3)(5/8)/(2+5/8)^2$. The formula for $n$ gives $t'<13/100$, so $t<(13/100)z$.

Both $r$ and $z$ are below one. Together they use at least three leaves. Indeed if $r\ge1/4$ then $z=B(1+r)>2/3$, and otherwise $r$ alone costs three. If $P\le2/3$, then $q<2(P/\alpha-1)\le10/63$, requiring at least three further leaves, impossible. If $2/3<P<1$, then $P$ uses two leaves, leaving $q=1$, yet $q<2((4/5)/\alpha-1)<1$. Therefore $P=1$.

Now $q\ge(3/5)(1+r/(1+t))$. If $q\ge2/3$, the width bound forces $r<1/2$ since $2/13>3/22$. This excludes $q=1$ by $\alpha>3/5$ and the formula for $q$. Also $r,z$ spend at least four in this case, for if $r$ spends two then $r\ge1/4$ and $z>2/3$. Thus $q>2/3$ is impossible. Finally $q\le2/3$ implies $9r\le1+t$. Now $r$ has at most three leaves, and $1/8\le r<1/4$. All three are necessary. The one remaining site leaf gives $z\le2/3$ so $t<1/8$, contradicting $9r\le1+t$. This finishes the two-single case.

\para{A separate one-sided observation for sections 12 and 18}
The calibrated-source lemma of section 9 extends to four charges on one side. Induct on the number of outward labels as there. At the first differing site the decorated chain must again be shorter by at least two, with length at least two. The bare chain has inward message at least $3/5$. With two or more charges at the site the same attenuation proof works since at most two remain internally. A single site charge would require a decorated inward message at least $9/10$, so all three further charges must occur at the last internal vertex (with two there the bound is $8/9$).

For a positive input interval each extra bare step multiplies its relative width by $l/(1+l)\le2/5$, with $l$ the previous minimum. A final scaling does not affect it. At decorated length two the width is at least $1/8$, above the bare length-four value $1/9$. At greater length its ratio to the same-length bare width is $q(1+l)/(1+ql)\ge3/17$ for final multiplier $q\ge1/8$, since $l\ge1/2$. This exceeds $(2/5)^2$, proving the observation. The width proof for two singles did not assume this observation.
\newpage

%% file: PartII.tex
\place{11. Exact residual problem}{sec11}
\head{11. Exact residual problem}
\para{The budget ledger}
Order the three direction costs as $p\le q\le r$. In this section $e$ counts extras on the smaller-odds side. At least one direction costs at most three since $4+4+4>10$. If a double is present the smaller side has degree at least four. If at least two doubles occur it has degree at least six. Indeed if both degrees are at most five this follows from the sign and score product tests, with strictness at degree five because the third direction cannot be an adjacent label. If the smaller side has degree at most five but the larger side has higher degree, the same tests still work. Scores below $1/32$ imply odds below $1/32$ on some side, impossible also by the \emph{smaller} side's degree-five minimum. The equal-parity gap of at least two likewise forces the smaller variance below its minimum. All remaining double scores used in the product test belong to the smaller side.

With a single, pure cost three in the larger tree is impossible by the argument in section 9. Thus $e\ge3$ would leave room for at most one more smaller-side hidden leaf, forcing both other arms to cost exactly three with at least one pure in the larger tree. Without a single, $p\ge2$. Two doubles require at least three extras on the smaller side, one double at least one. Together with section 10 and $p+q+r+e\le10$, this gives
\[
\begin{array}{c|c|c}
 (p,q)&r&e\\\hline
 (1,3)&3,4&2\\
 (2,2)&2,3&3,4\\
 (2,3)&3,4&1,2\\
 (3,3)&3,4&0,1
\end{array}
\]
Read entries as necessary ranges, subject to a total of \emph{at most} ten. Multiple hidden leaves in an extra component still count individually. The two separate five-leaf budgets must still hold. If there is no single and the odds are equal, a bad point can only have opposite signs. In that case a double cannot occur by the tests above. Either side may be called smaller for the ledger.

\para{Conventions for the finish}
Letters for messages and scores will now be indexed by direction, independently of arm length. Write $T$ for the tree with greater branch odds $R^2$, $U$ for the other with odds $S^2$. Break ties arbitrarily. Write $P,Q$ for their extra products and $m_i,n_i$ for their messages in direction $i$. Then
\[
 R^2=P m_1m_2m_3,\quad I_i=R^2/m_i^2,\quad
 I_i I_j=(P m_k)^2,\qquad \{i,j,k\}=\{1,2,3\}.
\]
Use $S,Q,n,J$ on the second side. The common absolute slope ratio from $T$ to $U$ is $\tau=\sqrt{V_U/V_T}\le1$. The sign is the same at every peeled comparison since the outward transitions cancel.
\newpage
\place{12. Where chains can be compared}{sec12}
\head{12. Where chains can be compared}
\para{A calibrated arm of total cost through three}
Its message must be identical on both sides. Induct on the number of labels in the arm, starting with the calibrated exterior and peeling matching activities toward the source as in section 2. A matching paid site removes at least one charge on each side. If only one candidate pays, use section 9. At a first differing site with attachments on both sides, there is at most one remaining internal charge. If both paths have length one, unequal multipliers cannot match. If just one does, the zero input rules it out. Otherwise both lengths are at least two. A nonzero length difference is at least two by ordered equality. The ratio of the smaller to the larger site factor is at least $3/8$ (one factor is for one path and the other uses at most two leaves). Thus the shorter slope relative to the longer is at least $(3/8)(1/2)/(2/5)^2>1$. At equal lengths a single internal multiplier strictly decreases the width divided by the minimum, regardless of the site scaling. To see strictness, the ratio equals the absolute determinant of the two-path-state matrix divided by the smaller cross product of its entries. The determinant is the product of internal activities in absolute value. Reducing a single multiplier from one to $q$ reduces either cross product by a factor strictly above $q$. In each pair of complementary endpoint conditions the two occupation probabilities at the changed vertex sum to less than one. Each is at most $1/2$, and at least one is strictly below by a forced or potentially occupied neighbour. Equivalently differentiate in the multiplier. With no internal change use nesting.

After excluding the cases of length one as above, suppose only the scaled side carries an attachment at that site. It has multiplier at most $2/3$ when there is one site charge. In this one-site-charge case, if there is no internal charge on the scaled side, its minimum input is at most $4/9$ (for length two at most $1/3$), while the opposite minimum is at least $1/2$. If both sides have an internal charge the scaled maximum is at most $8/15$ at length at least three while the opposite maximum is at least $5/9$ (at length two it is one). At scaled length two its minimum is at most $4/9$.

For the two-charge multiplier with a single opposite internal charge, the scaled minimum at length two is at most $2/5$. At length at least three its maximum is at most $8/15$. In the latter case the unscaled maximum is at least $5/9$ as in the preceding paragraph. This lower bound follows since at least one of the two inputs to the last step is at most $4/5$. For length three take the input starting at one, and at longer lengths both satisfy this bound. For length two the maximum equals one. These arguments exclude a differing site. Equal effective activities all the way give equal messages even if their realizations differ.

\para{Applying this at the bad vertex}
For a cost-three arm, the next calibrated endpoint thus has matching outward messages except possibly for hidden-only neighbours at that endpoint. Start there or at a label and peel while the exterior activities match. If any charges disappear, at least two disappear together, leaving at most a single. A residual single still has the local signature by the same proof (in the uses below the smaller degree is at most five). Otherwise there is a first mismatch at a site with hidden multipliers and possibly some interior multipliers. The site has a common exterior product $w>0$, excluding its hidden multipliers. Each peeled step was the same nonconstant affine map, hence preserves the sign and ratio of the two slopes. We only need $w\le1$. For cost four we use this description only if all four are paid on one side, covered by section 10. Other cost-four arms are bounded at the first neighbour without peeling.
\newpage
\place{13. Two readings of the same endpoint}{sec13}
\head{13. Two readings of the same endpoint}
Consider an arm of length $N$ from $v$ to the site. Put $F=\left(\begin{smallmatrix}1&1\\1&0\end{smallmatrix}\right)$, $D(q)=\operatorname{diag}(1,q)$. Write
\[
 W=F D(q_1)F\cdots D(q_{N-1})F=\begin{pmatrix}a&b\\c&d\end{pmatrix}.
\]
The column index is the site occupation, the row index is $X_v$. The $q_i$ are the internal hidden products, with empty product one. The terminal activity $t$ multiplies the second column. Thus $m=(c+td)/(a+tb)$ is the message and $I=R^2/m^2$ is the score on this side.

\begin{center}
\begin{tikzpicture}[x=1.33cm,y=1cm,thick,ink]
\foreach \y in {1,-1}{
\draw(0,0)--(1,\y)--(6,\y);
\foreach \x in {1,2,3,4,5,6}{\fill (\x,\y) circle (2pt);}
\draw[rust](2,\y)--(2,1.55*\y) node[right]{$q_2$};
\draw[sea](6,\y)--(7,\y)node[right]{$t$};
\fill[sea](6,\y) circle (3pt);}
\fill(0,0) circle (3pt)node[left]{$X_v$};
\node at (4,0){\small independent given the same bit};
\end{tikzpicture}
\end{center}
The lines marked $q_2,t$ indicate weights, not extra vertices. Draw two independent site readings conditional on the same bit $X_v$. The resulting ordered table is determined by the mean $u$ and second moment $v_2$ of the conditional response. Its $(1,1)$ entry is $v_2$, its off-diagonal entries are $u-v_2$, and its determinant is $v_2-u^2>0$. Row $i$ of $WD(t)$ normalized by its sum is the conditional endpoint law at $X_v=i$. Since $I(c+td)^2/(a+tb)^2=R^2$, the row weights are proportional to $(a+tb)^2,I(c+td)^2$. Thus the two-reading table is the normalization of $D(t)W^\top D(I)W D(t)$. Hence
\[
 \boxed{\quad\mathcal E(W,I)=\frac{ab+Icd}{|\det W|\sqrt I}
       =\frac{u-v_2}{\sqrt{v_2-u^2}}.\quad}
\]
These two readings are an algebraic device. The observer never has to sample conditionally on a hidden bit. The positive statistic must be identical on the corresponding arm of the other tree. The exterior $t$ cancels even when the two terminal multipliers differ.

\newpage
\head{13 continued. Uniform estimates for all lengths}
For Fibonacci numbers $F_0=0,F_1=1$ put $A_N=F_NF_{N+1}$ and $t_N=A_{N-1}/A_N$ for $N\ge1$. At length at least two write
\[
  \mathcal E/A_N=(x+t_N I y)/\sqrt I,\qquad
  x=ab/(A_N|\det W|),\qquad y=cd/(A_{N-1}|\det W|).
\]
Bare chains give $x=y=1$. Always $x,y\ge1$. Decreasing an internal multiplier by a factor $q$ scales the absolute determinant by $q$. For each fixed pair of end bits the old occupation probability of the changed internal vertex was at most $1/2$, by deletion of that vertex from a set containing it. Each entry retains at least $(1+q)/2$ of its value, so each row product retains at least $q$. This also shows monotonicity under further decreases.

\para{One internal change}
For one multiplier $q\in[1/2,2/3]$ at position $j$, with $k=N-j$, the following closed intervals suffice.
\[
\begin{array}{c|cc}
 &x&y\\\hline
 N=2 &[5/4,3/2]&[3/2,2]\\
 N\ge3,\ j=1 &[10/9,4/3]&[3/2,2]\\
 N\ge3,\ j\ge2 &[143/120,5/3]&[10/9,5/3]
\end{array}
\]
For $N\ge4,j\ge2$ improve the upper bound for $x$ to $13/8$. At $N=3,j=2$ we have $x=(2+q)/(3q)\ge4/3$ and $y=(1+q)/(2q)\ge5/4$ since $q\le2/3$. To verify all lengths put $D_q(a,b)=(1+qab)/(1+ab)$. For $p=u_{j-1}$ in row zero and $p=u_{j-2}$ in row one the respective correction is
\[
 D_q(p,u_{k-1})D_q(p,u_{k-2})/q.
\]
Indeed the old occupation odds at the marked position are the product of the two incident vacancy messages with the ends fixed. Each $D_q$ decreases in either input. Use the monotonicity just proved to take $q=1/2$ for maxima and $2/3$ for minima. For either index $i=j,k$ use $1,2,3$ exactly and for $i\ge4$ use $u_{i-1}\in[3/5,5/8]$, $u_{i-2}\in[3/5,2/3]$ by nesting. These sixteen boxes give the table (\texttt{Boxes61.tests} and \texttt{Tail61.table}, where the input indices to the latter are $j-1,k-1$). At $N=2$ for any $q$ the exact factors are $(1+q)/(2q),1/q$.

\newpage
\place{14. A short arm cannot hide the length gap}{sec14}
\head{14. A short arm cannot hide the length gap}
With shorter length $N\ge2$, normalize both statistics by $A_N$. We have $t_2=1/2$ and $1/3\le t_N\le2/5$ for $N\ge3$ by Fibonacci recurrence. The next factor $A_{N+1}/A_N$ is three for $N=2$ and at least $5/2$ always. The longer side, score $Z$, therefore has normalized statistic at least
\[
 \frac{A_{N+1}/A_N+Z}{\sqrt Z}\ge 2\sqrt{A_{N+1}/A_N}.
\]
A gap of two or more includes the factors $A_{N+2}/A_N\ge(5/2)^2$ and $A_{N+1}/A_N\ge5/2$ in the numerator, giving at least $2(5/2)^{3/2}$. These bounds apply with arbitrary interior changes on the longer path. On a bare short side the statistic decreases for score $X<2$, hence $X<1/9$. At $1/9$ already $(1+t_N/9)3$ is below the respective minimum. At short length one the statistic itself is $1/\sqrt X$, so $X\le1/8$ for a length gap.

\para{Cost three}
Consider a direction of total cost three. For sections 14--15 assume both scores strictly above $1/8$. Section 17 checks this prerequisite. At degree at most four it follows already from the score times message being at least $1/8$. After peeling, there cannot remain a single since its smaller score is at most $1/9$. A length-one arm against a longer arm was just excluded. Two length-one arms have the same zero response to an occupied source and therefore calibrate by the first two moments.

If one side pays at most one, it is internally bare. Indeed, were its one charge internal, the opposite site factor would be at most $4/5$ with a bare interior or $2/3$ with a single internal charge. Its scaled inward vacancy is then at most $8/15$. On the once marked side the inward vacancy is at least $5/9$. A marked last vertex gives at least $3/5$, and an unmarked last vertex sees vacancy at most $4/5$ from the marked or earlier internal vertex. This contradicts equality of site means. Here the inward vacancy is the message from the neighbour on the path to $v$, computed by starting with the inward vacancy from $v$ in $[1/2,1)$. The scaled vacancies must agree since they give site odds after multiplication by the common exterior.

\newpage
\head{14 continued. The shorter side pays twice}
Thus for unequal lengths the short side pays at least two. Otherwise it is internally bare and would have score below $1/9$. In fact it has exactly one internal mark using a single leaf. To see this, the other chain is internally bare, of length at least three, so if the short chain pays all three it must have a site multiplier. If the opposite side pays one, that charge must be at the site. Two short-side interior charges with no short-side site charge would give an opposite scaled vacancy at most $4/9$, below $1/2$. With just one short-side site charge and two interior charges against a bare side, the scaled vacancy is at most $(2/3)(8/9)=16/27<3/5$, below the bare inward minimum. This leaves the asserted single mark, since the short interior cannot be empty by section 14's bare bound.

\para{At actual degree three}
The short score $X$ is at least $1/(4m)$, where $m$ is its first message. Thus $X\ge5/16$ for a mark at position one, and $X\ge3/8$ otherwise. The table lists upper bounds on the numerator of the normalized statistic and necessary lower bounds for its square required by the longer arm.
\[
\begin{array}{c|ccc}
 & X_{\min}& x+t_N X y\text{ at most}&\text{required square}\\\hline
 N=2 &5/16&3/2+X&12\\
 N\ge3, j=1 &5/16&4/3+4X/5&10\\
 N\ge3, j\ge2 &3/8&5/3+2X/3&10
\end{array}
\]
In each row $(a+bX)^2/X$ with the stated numerator is strictly below the required square at $X=X_{\min}$ and $X=2$, hence throughout by convexity. Thus this shorter side needs at least one extra neighbour. And even with $X\ge1/8$ the bound $(5/3+X)^2/X$ is strictly below $125/2$ at both ends. Therefore the gap is one and the sign negative. In particular a cost-three direction with negative sign (a negative triple) in this range spends at least two leaves on a side with extras.

\newpage
\place{15. At equal lengths the mark points to the larger odds}{sec15}
\head{15. At equal lengths the mark points to the larger odds}
For a cost-three direction of equal lengths the two interiors cannot both be bare. Indeed the statistic determines the score on a bare chain, and then the ratio of diagonal entries of the common table, $t^2(b^2+I d^2)/(a^2+I c^2)$ in section 13 notation, determines the terminal activity. The two paths would calibrate the branch. Only one interior can be decorated, by the payment rule above.

\para{Possible marks}
At length at least three the decorated side has one internal mark carrying one leaf by the same $16/27$ comparison if all three are there, or by the $4/9$ comparison if only two are there and both internal. At length two let $q$ be its internal multiplier. Again $q\le2/3$. The only additional possibility has two charges inside and a single at its site against a bare chain. This requires its inward vacancy to exceed $3/4$, hence $q<2/3$ by the incoming minimum $1/2$.

\para{Direction of change}
Write $I,J$ temporarily for the decorated and bare score, $m,n$ for their messages, $t=t_N$, $w=\sqrt{I/J}$. Equality of the two statistics gives
\[
     w=x+tJw(wy-1).
\]
Since $x>1,y\ge1$ and the bare statistic decreases up to score two, $I>J$, so $w\ge x$. Indeed if $I\le J$, the decorated statistic at $I$ would strictly exceed the bare one at $J$. At length two $w\ge5/4$ and $n/m\le(2/3)/(3/5)=10/9$. At greater length with $j=1$ the decorated message is at least $1/(1+(2/3)^2)=9/13$, above $n\le2/3$. With $j\ge2$ we have $n/m\le6/5$ by $m\ge5/9$. But with $tJ\ge1/24$,
\[
 w\ge143/120+\tfrac1{24}\tfrac{143}{120}
        (\tfrac{143}{120}\tfrac{10}{9}-1)>6/5.
\]
Thus $I m^2>J n^2$ throughout. The decorated side is $T$. Every positive triple in this range spends at least two in $T$.

\para{A stronger gain}
If $N\ge3$ and $J\ge9/20$, then $w>633/500$. Indeed on $1\le w\le633/500$ the expression $a+(3/20)w(bw-1)-w$ is decreasing and positive at the right endpoint for $(a,b)=(10/9,3/2)$ or $(143/120,10/9)$. Use $tJ\ge3/20$ in the displayed equation.
\newpage
\place{16. Revisiting two or more doubles}{sec16}
\head{16. Revisiting two or more doubles}
The second-moment statistic handles the mixed case. First, the positive two-step double with $I=5/4$ never occurs at our trivalent vertex. It requires the other larger-side messages to have product at least $5/6$, since its own message is at least $2/3$. Both charges in this double are on the larger side. At most three remain there. One other direction has at most one larger-side charge and thus sends at most $4/5$ by section 8. This applies also to a lone double.

For two or more doubles $U$ has $e=3$ or $4$ extras. The larger side has degree at most four. Consider a double with no $U$ charge. Apply the local tests of section 4 with $I>1/8$ and $R^2\ge1/16$ from the degree bound on $T$. With the positive two-step case excluded, the $U$ length is two and the decorated $T$ length is at least three. The $U$ score satisfies $J\ge2^{-(2+e)}/(2/3)\ge3/128$. Hence by section 9 only the following need checking.
\begin{itemize}
\item With one internal multiplier $q=1/2$, the site factor is $2/3$ and the internal mark is last. Length at least four has minimum input at least $1/2$, since before the mark all inputs are at most $2/3$. At length three the inputs are $8/15,4/9$, giving $J=1/35,I=7/5$. This requires $e=4$. Both other directions are doubles, each sending at most $4/5$ into $T$ by the first-message argument in section 8. Their product cannot reach $(7/5)(1/2)$.
\item With the site fork $4/5$, length four gives inputs $12/25,8/15$ and $J<3/128$ by direct substitution. Length three alone survives, with $J=1/21,I=7/12$, and negative sign.
\end{itemize}

\para{Four extras}
All arms are doubles and at least two are bare in $U$. Their $I$ scores force the third larger message to be $7/12$. The third arm pays one in each tree since each tree has just one leaf left after these charges and the four extras. At a common site the longer $T$ path has length at least three so sends at least $3/5$. At distinct sites the $U$ path has length one and the $T$ path has even length by the common negative sign. Length two again sends at least $3/5$, and at length at least four the $U$ score is at most $1/360$ by the bare input ratio bound (one internal decoration only reduces relative width, section 12). Neither works.

\newpage
\head{16 continued. Three extras}
\para{Some double bare in $U$}
Its other five smaller messages have product $J_i n_i\le2/63$. Each factor is at least $1/2$. Hence $n_i\ge21/32$ and every other smaller message is at most $32/63$. Another bare double is impossible. A second double paid entirely in $U$ cannot have length one there ($n\ge5/9$) or length at least three there (the unscaled side would have odds at most $(2/3)^2/21<1/16$, by the list in section 9). The positive case is excluded. A mixed double with different sites has length one on the smaller side and $n\ge3/5$. Thus the other double has bare interiors with shorter length two in $U$ by $n\le32/63$. The $T$ length must be three by the equal-parity gap bound of section 9, which excludes any gap of at least two here.

With $z$ the terminal activity in $T$ divided by that in $U$, interlacing forces $3/4<z<1$ (the opposite scaling gives a nested interval or a forbidden short score above two, section 4). The absolute cross ratio
\[
 \frac{(2z/3-1/2)(1-z/2)}{(1/2-z/2)(1-2z/3)}
\]
increases strictly there by grouping the first and third linear differences into one ratio and the second and fourth into another. This must match the first double at $z=4/5$ by section 8, forcing the same score and hence the same smaller message, impossible.

\para{Both doubles mixed}
In this case there is no double bare in $U$. Both doubles are mixed since $U$ has only two leaves left after its extras. The other direction is now pure cost three in $T$, since another double would be bare in $U$. There are no $T$ extras. In either double, distinct sites would place the scaled length-one path in $U$. At opposite length at least three $J\le1/48$ contradicts degree six. At length two the signature gives $Im=(z-A)(1+w)/((1-z)(1+wA))\le1/4$ by maximizing at $A=3/5,z=2/3,w=1$ (decreasing in $A$, increasing in $z,w$), yet the other two larger messages have product strictly above $1/4$. Thus both doubles have bare interiors and one site charge per tree. By section 4 the $T$ lengths are greater, at least three, with $3/5\le m_i\le2/3$, and the sign is negative by the variance gap test of section 9.

\newpage
\head{16 continued. Multiplying the two length tests}
Index the doubles by $1,2$. Each has $J_i<1/9$ by section 14. With $c=5/2$, or $c=3$ when both short lengths are two, we have
\[
 \sqrt{J_i/I_i}\le\frac{1+J_i/2}{c+I_i}
 <\frac{19/18}{c+I_i}.
\]
Since $\sqrt{I_1 I_2}=m_3$ and $\sqrt{J_1J_2}=Qn_3$, multiplication and $(c+I_1)(c+I_2)\ge(c+m_3)^2$ give
\[
 Q n_3<\frac{m_3(19/18)^2}{(c+m_3)^2}.                  \tag{1}
\]
Consider the third arm, lengths $L,M$ in $T,U$. Its site multiplier in $T$ is below one by one-sided rigidity and peeling. Neither path has length one by adjacency or nesting. If $T$ were shorter, the degree-three short-arm test of section 14 would apply. The longer interior is bare here. The short score is at least $1/4$, so the bare upper cut, single-mark reduction and degree-three test apply without a lower bound on the longer score. So $L>M$.

If $M\ge3$, the larger-odds path cannot have a mark at its first internal position. Indeed the bare inward vacancy is at least $3/5$. A single site charge in $T$ fails by $16/27<3/5$. With two or three site charges the last internal position must be marked, since $(8/9)(2/3)<3/5$. Thus $m_3\le2/3$. The right side of (1) increases up to this cut and is there below $3/40$, whereas $Q n_3\ge(1/8)(3/5)$.

Hence $M=2$. Now $J_3\ge3/64$ and $I_3\le8/9$. The short statistic divided by $A_2$ is at most $(1+(3/64)/2)/\sqrt{3/64}$. This excludes $L\ge4$, so $L=3$. Any internal change includes a multiplier at most $2/3$. If both internal charges are at one position and the site carries just one, inward matching above $1/2$ requires a last-position multiplier below $2/3$. By the two length-three rows in section 13 the normalized statistic in $T$ is then at least
\[
 \min\{10/3+(3/2)I_3,\ 4+(5/4)I_3\}/\sqrt{I_3},
\]
too large even at $8/9$. Therefore $T$ is internally bare here.

\newpage
\place{17. The five final cost patterns}{sec17}
\head{17. The five final cost patterns}
Now $m_3\in[3/5,2/3]$ and $I_3=m_1m_2/m_3\le20/27$. Comparing $(3+I_3)/\sqrt{I_3}$ with $(1+J_3/2)/\sqrt{J_3}$ gives $J_3<9/160$. Thus $Q n_1n_2=J_3 n_3<3/80$, so both $n_1,n_2<3/5$. Both short lengths are two. But (1) at $c=3,m_3=2/3$ is below $1/16\le Q n_3$. This excludes two or more doubles.

\para{Applicability of the triple rules}
When there is no single or double, each actual degree is at most four. With exactly one double, $e\le2$ by the budget. Only a negative double remains, with $J\le1/8$, so $e=2$. Indeed all cases with $J\le1/48$ or odds below $1/32$ are excluded by degree at most five on the smaller side, the positive two-step case by section 16, and the remaining negative double bounds are in sections 4 and 9. This excludes $(2,3,4)$ and leaves no extras in $T$ for $(2,3,3)$. With a single we also have $e=2$, and its score is at most $1/9$. For each other arm the smaller-side score is strictly above $1/8$ since its product with the double or single score is strictly above $1/64$. At least one of the three remaining messages comes from a labelled direction and is strictly above $1/2$. An adjacent labelled leaf in either tree forces calibration by the moments, as its activity one precludes an opposite longer response with equal mean and variance (its conditional values are $0,1/2$, the full admissible interval). The larger degree is at most four. Thus sections 14--15 apply in every case.

\para{With a single}
A negative cost-three direction cannot be shorter in $T$. If it spends two there and one in $U$, its interior mark is at least $1/2$ and its terminal multiplier relative to $U$ at least $3/4$. If it spends all three there, the terminal multiplier must be at least $3/4$ by the longer bare inward vacancy at least $3/5$ and marked vacancy at most $4/5$. Either way the absolute slope ratio is at least $(3/4)(1/2)/(2/5)=15/16$, above the single's $5/6$ ceiling. Thus the triple spends at least two in $U$. The alternative of three in $U$ violates the budget since $e=2$ and the single costs one there. This rules out $(1,3,3)$ and forces the $U$ allocation $(1,2,0)$ in $(1,3,4)$.

\newpage
\head{17 continued. Equal lengths in two directions}
\para{Without a single}
In $(2,3,3)$ both triples must be shorter in $U$ since only that tree has extras. This uses at least four there besides two extras. In $(3,3,3)$ at most one extra is available. A negative sign would require all three triples to spend at least two on the same side. A positive sign spends at least two per triple in $T$ by section 15. Either alternative exceeds five.

\para{Pattern $(3,3,4)$}
Neither side has extras. In each of the cost-three directions the two candidates have equal lengths and both are internally decorated in $T$. Hence at least three of the four charges of the last arm are in $U$. In particular $m_3\le4/5$ by section 8. The possible $U$ allocations are $(1,1,3)$ and $(0,1,4)$ up to exchange of the first two arms. This allows a triple paid entirely by $T$. At least one of the two triples does spend one in $U$, since $T$ cannot pay six.

Suppose one triple has length two. On that arm $i$ we have $x\ge5/4$, $y\ge3/2$, $t_2=1/2$. The other side has $(1+J_i/2)/\sqrt{J_i}$, so $J_i<2/5$ by comparing at $2/5$ with $2\sqrt{(5/4)(3/4)}$. If the other cost-three direction has length at least three then $J_i=n_j n_3/n_i\ge(3/5)(1/2)/(2/3)=9/20$, impossible. If both have length two, take $i$ paying one in $U$. This charge is at the site, hence $n_i\le5/8$, and $J_i\ge(1/2)^2/(5/8)=2/5$, again impossible.

Thus both lengths are at least three and $J_i\ge9/20$ for both. Multiply the two strict gains from section 15.
\[
  \frac85 < (633/500)^2 < \sqrt{I_1/J_1}\sqrt{I_2/J_2}
  =m_3/n_3\le\frac85.
\]
No assumption of a common exterior or a common chain shape on the last arm is used.
\newpage
\place{18. One single, one triple, one quadruple}{sec18}
\head{18. One single, one triple, one quadruple}
Index the arms by cost. The $U$ side pays $1,2,0$ and has two extra neighbours. The $T$ side pays $0,1,4$ with no extras. Adopt the single notation $c=m_1,b=n_1$,
\[
 R^2=\alpha c^2,\qquad S^2=H b^2,\qquad
 H=\frac{\alpha}{(2+\alpha)^2},\quad
 c=\frac{1+w}{2+w},\qquad b=\frac1{1+wz},\quad
 z=\frac{1+\alpha}{2+\alpha}.
\]
Here $w>0$ is the single's common exterior. The triple is shorter in $U$, with length $M\ge2$ there and $M+1$ in $T$. Thus $3/5\le m_2\le2/3$, $n_2\ge5/9$, and $U$ has one internal mark on this arm. Indeed a marked first vertex sends at least $3/5$, and a bare first vertex seeing an input at most $4/5$ sends at least $5/9$.

\para{The quadruple}
After peeling, by the one-sided observation at the end of section 10 it has a site multiplier $z_*<1$ in $T$ against a bare $U$ arm. Its lengths satisfy $2\le L'<M'$ in $T,U$. Indeed length one is excluded by adjacency or nesting, and a longer $T$ would give $\tau\le2/5<5/12$. Hence $3/5\le n_3\le2/3$.

\para{Bounds on the triple scores}
We have
\[
 m_2m_3=\alpha c,\qquad Q n_2 n_3=Hb,\quad Q\ge1/4,\qquad
 I_2=m_3^2/\alpha,\quad J_2=(Q n_3)^2/H\ge81/400.
\]
If $\alpha\ne1$, then $\alpha\le2/3$ and $H\le3/32$. Thus $J_2\ge6/25$, $b\ge(1/4)(5/9)(3/5)/(3/32)=8/9$, $w\le5/24$, and
\[
 I_2=\alpha(c/m_2)^2\le(2/3)\left(\frac{1+5/24}{2+5/24}\frac53\right)^2<16/25.
\]

\newpage
\head{18 continued. The last length comparison}
\para{When $\alpha=1$}
Here $m_3=c/m_2>3/4$. First exclude $L'=2$. Write $q\ge1/8$ for the internal multiplier, possibly one. At least one of the four charges must be at the site. Then $I_3=m_2^2\in[9/25,4/9]$, $J_3\le25/81$. The statistic divided by $A_2$ on the $T$ side is at most $(9/2+4 I_3)/\sqrt{I_3}\le99/10$. At $M'\ge5$ the bare statistic is at least $2\sqrt{A_5 A_4}/A_2>99/10$, and the sign forces $M'$ odd. Thus $M'=3$.

The larger response on $T$ (at $X_v=1$) must exceed the larger response on $U$ (at $X_v=0$). The two are the common mean plus the common standard deviation times $1/R$ and $S$ respectively, with $RS<1$. Therefore $z_*>2/3$, by comparing the inputs $z_*$ and $2/3$. At least two site charges are necessary, giving $q\ge1/4$. But then
\[
 \mathcal E_T/A_2\le(5/2+2 I_3)/\sqrt{I_3}
 <(3+J_3)/\sqrt{J_3}=\mathcal E_U/A_2
\]
by the endpoint bounds $9/25,25/81$ and monotonicity.

For $L'\ge3$, the first internal position must be marked since $m_3>3/4$. If the site has one charge, at most two charges remain for the last internal position, giving scaled inward vacancy at most $16/27<3/5$. Hence the site uses at least two. Its factor is at most $8/9$ since the first position is marked. Thus the last internal position must also be marked by $(8/9)(2/3)<3/5$. Exactly one charge is available at the first position, giving $m_3\le4/5$ and $I_2\le16/25$. Moreover $M=3$ is impossible since $m_2\le5/8$ at bare interior length four, so $c=m_2m_3\le1/2$.

\newpage
\head{18 continued. Conclusion}
In all cases $I_2\le16/25$. Therefore
\[
 \mathcal E_T/A_M\ge (5/2+I_2)/\sqrt{I_2}\ge157/40.
\]
On the $U$ side the statistic divided by $A_M$ is bounded above by $(a+dJ_2)/\sqrt{J_2}$ with the following entries from section 13.
\[
\begin{array}{c|ccc}
 &a& d& J_2\text{ at least}\\\hline
 M=2&3/2&1&81/400\\
 M\ge3,\ j=1 &4/3&4/5&81/400\\
 M\ge4,\ j\ge2 &13/8&2/3&81/400\\
 M=3,\ j=2 &5/3&2/3&6/25
\end{array}
\]
Here $j$ is the unique internal mark on the shorter path. The final row uses the exclusion just proved when $\alpha=1$. Again the square is convex. At the given lower endpoint and at $2$ each upper bound is strictly below $157/40$. This contradiction removes $(1,3,4)$ and completes the proof. \hfill$\square$

\para{What the threshold says}
The five-leaf conclusion is universal over the two budgets separately. The counterexample is asymmetric. Neither a common tree order nor a common count of hidden leaves is imposed. The result does not make the branch law uniquely identifiable in an arbitrary latent binary model. Here it is the allowed integer tree structure that limits changes of the two-reading table.

%% file: Appendix.tex
\newpage
\renewcommand{\running}{A separate result with one extra statistic}
\place{Appendix A. A single oriented statistic}{oriented}
\head{Appendix A. Counting triples after a change of signs}
\para{Theorem 3}
Use the experiment of Theorem 1 and suppose all pair tables agree. Replace the two separate budgets by $h_T+h_U\le9$. Fix \emph{any} common reference label $o$ (here a label, unrelated to the centre in Figure 1). Put
\[
 e_i=\operatorname{sgn} C_{oi},\qquad
 Y_i=(1-e_i)/2+e_iX_i,\qquad N=\sum_i Y_i .
\]
Then the two label laws agree if and only if the two values of $\E\binom N3$ agree. This is the expected number of triples of ones in the transformed observation, a single scalar. The signs are determined by the pair data, including $e_o=1$.

\para{At most one exceptional branch}
For $k=2$ there is nothing to prove. We use only the local tests in sections 2--4, without any four-leaf assumption on either tree. At an uncalibrated branch exclude any one labelled direction, counting the hidden leaves in all other directions and extras across both trees. This count is at least five. To see it directly, suppose the count were at most four. Every remaining labelled direction costs at least one by section 2. Thus each actual degree is at most $d+4-(d-1)=5$. Every score therefore exceeds $1/16$. This rules out $H\le1/48$ for any longer single by section 3. A single must have the length-two signature, forcing degree at least five on its smaller side. This consumes all four units, so every remaining direction is a single. Two singles require degree at least six, impossible. Without singles there are exactly two remaining directions, both doubles, with actual degrees three. At degree three both scores exceed $1/4$, whereas each double in section 4 has a smaller score below $1/4$ or needs degree at least five. These local tests use no bound on the cost in the omitted direction. For two exceptional branches choose the direction toward the other at each. The two counts use disjoint leaves in each tree, requiring at least ten in total.

\para{Why the signs agree}
At the median $v$ of labels $i,j,l$ the difference of their raw triple expectations equals that of their central moments, by the common lower moments. Conditional independence gives this difference as
\[
 \bigl[(1-2p_v^T)r_v-(1-2p_v^U)\bigr]\,
 V_v^U\beta^U_{vi}\beta^U_{vj}\beta^U_{vl}.
\]
Here $r_v$ is the scale of section 1. Its bracket vanishes exactly at calibration, by squaring as there. For $Y$ the difference is multiplied by $e_ie_je_l$. Each $e_i\beta^U_{vi}$ has sign $(-1)^{\operatorname{dist}_U(o,v)}$ by edge parity. Consequently all nonzero differences have one sign. Every exceptional branch is the median of some triple. Since $\binom N3=\sum_{i<j<l}Y_iY_jY_l$, equality of the expectations forces calibration everywhere and hence full equality. The converse follows by taking expectations. \hfill$\square$

The budgets are incomparable. $(5,5)$ belongs to Theorem 1 only, while $(3,6)$ belongs to Theorem 3 only. Without the flips the claim fails, for instance on the verified 19-label example with budgets $(2,7)$ in \texttt{Case97.K19.cancellation}. No optimality of nine is asserted.
\newpage
\input{Example.tex}
\newpage
\input{Cancellation.tex}
\renewcommand{\running}{Related work and verification}
\place{Appendix B. Related work}{literature}
\head{Appendix B. Which object is determined?}
\para{The same independent-set model}
Masumoto [4, Theorem 1 and \S8] gives the first column on p.~\pageref{regimes}. We share the experiment, the reduction to the labelled span and the conditional-independence identities of [4, \S3]. There, third moments resolve a branch before the suppressed paths are reconstructed. Here these moments are unavailable. We instead rule out an incompatible branch by counting unobserved leaves. Combining the two theorems gives isomorphism from pairs under the two-leaf promise. This answers the question in [4, \S1] about the need for third moments under that promise. It is a consequence on paper, separate from our Lean statement. Wagner and Wang [7] study trees that agree even in independent-set counts by size. Our trees in Figure 1 have different total counts but equal normalized pair tables. We do not claim priority.

\para{The same question for a different interaction}
For zero-field Ising trees, Bresler and Karzand [8, Theorem H.1] express subset marginals via correlations within the subset. Kandiros et al.~[1, Theorem 1] bound the total variation distance between leaf laws in that model by a function of pair-correlation errors. Their bound vanishes at zero error even on different trees. Flip symmetry gives single-site probability $1/2$. Our interaction forbids $11$ while allowing $00$, and every site has probability below $1/2$. Theorem 1 above is exact and gives no quantitative stability bound.

\para{General Markov trees}
Chang [6] distinguishes the topology question from recovery of the transition matrices using triples. Choi et al.~[3, \S2.3, Proposition 3 and Theorem 5] reconstruct a \emph{minimal} tree from information distances under C1 (hidden degrees at least three) and C2 (adjacent variables neither independent nor perfectly dependent). Even after recovering the reduced topology we must still determine the law carried by it.

For a fixed binary latent tree, Zwiernik and Smith [2, Theorem 5.4 and Corollary 5.5] study the parameter fibre given the \emph{whole} observed law. When every inner node retains degree at least three in their observed forest (as happens if all leaf covariances are nonzero and all inner degrees are at least three), the ambiguity consists of internal state relabellings. At the median of three leaves the squared coded mean is $\mu_{ijk}^2/(\mu_{ijk}^2+4\mu_{ij}\mu_{ik}\mu_{jk})$ in terms of central moments. This uses three nonzero covariances and a third moment. The pair data need not fix this quantity for general latent models, as the star on p.~\pageref{regimes} illustrates.

\para{Observing the entire set}
Srivastava and Wang [5, Theorems 3.1--3.2] study sample complexity for recovering a sparse random graph from full hard-core samples. Our unknown graph is a tree and only the marked leaves are observed.

\small\setlength{\parskip}{3pt}
\para{References}
[1] V.~Kandiros, C.~Daskalakis, Y.~Dagan and D.~Choo.
\href{https://proceedings.mlr.press/v195/kandiros23a.html}{Learning and Testing Latent-Tree Ising Models Efficiently}. COLT, PMLR 195 (2023), 1666--1729. Author order follows the PMLR index.

[2] P.~Zwiernik and J.~Q.~Smith.
\href{https://doi.org/10.3150/10-BEJ338}{Tree cumulants and the geometry of binary tree models}. Bernoulli 18 (2012), 290--321. \href{https://arxiv.org/abs/1004.4360v3}{arXiv:1004.4360v3}.

[3] M.~J.~Choi, V.~Y.~F.~Tan, A.~Anandkumar and A.~S.~Willsky.
\href{https://jmlr.org/papers/volume12/choi11b/choi11b.pdf}{Learning Latent Tree Graphical Models}. JMLR 12 (2011), 1771--1812.

[4] Y.~Masumoto.
\href{https://hexagonmath.org/2612.12965v1}{Recovering trees from leaf marginals of uniform independent sets}. Hexagon 2612.12965v1 (2026), preprint.

[5] P.~Srivastava and D.~Wang. \href{https://www.tifr.res.in/~piyush.srivastava/docs/hard-core-infer.pdf}{Inferring graphical structures}. Author manuscript, \S3.

[6] J.~T.~Chang. \href{https://doi.org/10.1016/S0025-5564(96)00075-2}{Full reconstruction of Markov models on evolutionary trees: Identifiability and consistency}. Math.\ Biosci.\ 137 (1996), 51--73.

[7] S.~Wagner and H.~Wang. \href{https://doi.org/10.1007/s00373-013-1360-6}{Indistinguishable trees and graphs}. Graphs Combin.\ 30 (2014), 1593--1605.

[8] G.~Bresler and M.~Karzand. \href{https://doi.org/10.1214/19-AOS1808}{Learning a tree-structured Ising model in order to make predictions}. Ann.\ Statist.\ 48 (2020), 713--737. Appendix numbering from \href{https://arxiv.org/abs/1604.06749v3}{arXiv:1604.06749v3}.
\normalsize\setlength{\parskip}{5pt}
\newpage
\place{Appendix C. Proof certificates and reproducibility}{audit}
\head{Appendix C. Formal statements and provenance}
\para{Theorem 1}
The public interface in \texttt{Statement66.lean} is
\[
 \texttt{PairLaw.threshold (h : }\mathbb N\texttt{) : Determines h}\;\leftrightarrow\; h\le5.
\]
The quantifiers are over the number of labels and the two orders, two simple graphs on finite ordinal types, and two injections. Each graph must be a tree. Each label has a unique neighbour. A missing leaf is any unmarked vertex with a unique neighbour. Probabilities are ratios of counts in $\mathbb Q$. The input cells have disjoint requirements with union of cardinality exactly two. The output allows arbitrary requirements. There is no metric witness, common order or matching of hidden vertices among the hypotheses. \texttt{Audit104.arbitrary} also gives the positive implication on arbitrary finite types.

\para{Proof structure}
The kernel proof uses \texttt{Law62.allOfScale} for the implication from calibration. The final exceptional configuration is localized via \texttt{isolated63}, \texttt{needle65}, \texttt{radius65} and \texttt{toModel}. In \texttt{Sharp66}, \texttt{noThin66} applies \texttt{Model.impossible} and \texttt{localClosed66} discharges the intermediate proposition \texttt{LocalLast65}. The counterexample is constructed in \texttt{Real63.six}. The proof in print groups the cases differently.

\para{The example and Theorem 2}
\texttt{Audit104.exactRank}, \texttt{exactCylinder} and \texttt{exactVariation} give the signed formula, the event criterion and the full distance. \texttt{Contrast104.differentEight} checks the displayed table. In \texttt{Paper.lean}, \texttt{Contrast104.retention} states the distance criterion for the projected measures themselves, by summing signed masses over the fibres of $P\mapsto P\cap R$. The earlier \texttt{Contrast104.minimal} gives a sign test. The connecting identity, with $\Delta$ the signed mass function, is
\[
 \tfrac12\sum_Z\Big|\sum_{P\cap R=Z}\Delta(P)\Big|
 =\max_{g:2^I\to\{-1,1\}}\tfrac12\sum_P g(P\cap R)\Delta(P).
\]
Choose the sign of the sum on each fibre, with either choice at zero.

\para{Theorem 3}
\texttt{PairLaw.appendix} uses the same two-label cell convention and gives both implications for any reference label. Its hypothesis is the \emph{sum} bound. It uses \texttt{Count97.resolve} for sufficiency and \texttt{PairLaw.countFromLaw} for necessity. The older \texttt{Audit97.law} is a sufficient condition on arbitrary finite types using joint occupations through order two. The 19-label witness is \texttt{Case97.K19.cancellation}.

\para{Source and replay}
The ancillary directory contains the complete sources (including JSON source manifests) and \texttt{README.log} with instructions for Linux, Lean 4.33.1 and Mathlib 4.33.1, commit \texttt{0df444a360eaa60ab8c11dca51a86af692955474}. The final entry is \texttt{Paper.lean}. The dependency checks for the cited endpoints report only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The files share foundations with [4]. Of its 56 Lean files, 24 occur byte for byte here and seven names recur with changed contents. See the attribution file for details.

\para{Method and status}
OpenAI ChatGPT/Codex systems developed the arguments, wrote the text and Lean proofs, searched the literature and ran the checks. Python was used for exact arithmetic and diagram generation. This primarily AI-generated manuscript has not undergone human mathematical verification or peer review. Formal checking applies to the stated Lean propositions. It does not certify every expository step, the literature search or priority.

%% file: Example.tex
\place{Appendix A. Worked orientation}{worked}
\head{Appendix A continued. A worked orientation}
Apply Theorem 3 to Figure 1. Write $c_j$ for the conditional probability of a group event given that the group root is vacant, minus its probability given that the root is occupied. Thus $c_j=u_j/120$ using the notation of p.~\pageref{factor}. For a specified event that is a product across groups the signed difference is
\[
     \pp_T(E)-\pp_U(E)=\frac9{20\,899\,208}\,c_0 c_1 c_2 .
\]
Each entry in the next table concerns just the indicated leaf in one group. The middle two columns condition on the group root $y$.

\begin{center}
\begin{tabular}{lcccc}
\toprule
role & $\pp(X=1\mid X_y=0)$ & $\pp(X=1\mid X_y=1)$ & $c$ & $c$ after flip rule\\\midrule
sibling (two) & $2/5$ & $1/2$ & $-1/10$ & $-1/10$\\
lone grandchild & $1/3$ & $1/2$ & $-1/6$ & $-1/6$\\
direct (three) & $1/2$ & $0$ & $1/2$ & $-1/2$\\\bottomrule
\end{tabular}
\end{center}

The last column uses label 0 as the reference. Its distance to every direct leaf is odd, and its distance to every other observed leaf is even, in both trees. Thus the oriented event for a direct leaf is vacancy. All six contrasts now point the same way and sum to $-28/15$. Summing over triples amounts to multiplying three copies of that sum. The other 600 triples give zero difference by the missing-group property. Therefore
\[
 \E_T\binom N3-\E_U\binom N3
   =\frac9{20\,899\,208}\left(-\frac{28}{15}\right)^3
   =-\frac{2744}{979\,650\,375}.
\]
Using a direct leaf as the reference reverses the sign of this difference. The raw unflipped count happens to distinguish these particular trees as well. The need for a sign convention in a universal result is witnessed by a different pair on the next page.

\para{Recomputing without the contrast identity}
For each triple, require an unflipped leaf to be occupied and a flipped leaf to be vacant. At a vertex store the numbers $(a,b)$ of consistent sets with the vertex vacant and occupied. With child counts $(a_i,b_i)$ the unconstrained counts are
\[
              a=\prod_i(a_i+b_i),\qquad b=\prod_i a_i.
\]
Set the forbidden entry to zero for each requirement. At the root divide $a+b$ by the unconstrained total. Summing the 816 probabilities gives $1203895849/15674406$ in $T$ and $34428503/448250$ in $U$ at reference 0. The file \texttt{figures.py} checks these calculations with exact integers and rational arithmetic for all 18 choices of reference. These evaluated means are supplementary arithmetic, separate from the Lean statement of Theorem 3.

%% file: Cancellation.tex
\place{Appendix A. Why the flips matter}{cancellation}
\head{Appendix A continued. Why the flips matter}
The following construction spells out the 19-label witness in \texttt{Case97.K19.cancellation}. Its budgets are $(2,7)$. It concerns Theorem 3 alone.

\para{A recipe for the trees}
Write $p_j$ for a path of $j$ new vertices starting at the end nearest its parent, and $[t_1,\ldots,t_m]$ for a new vertex with fresh copies of the indicated children. Put
\[
 F=[p_1,p_1],\qquad H=[p_1,p_2,[p_1,p_2]],\qquad
 E_4=[p_1,p_1,p_2,p_3],\qquad E_{11}=[p_1,F,p_4,p_4,F,H].
\]
From a centre $v$ make three paths ending at vertices $s_1,s_2,s_3$. At these vertices attach respectively $E_4,E_4,E_{11}$ as children. Label their $4+4+11$ leaves in order. There are no other labels.
\begin{itemize}
\item In the first tree the three paths have length two. Attach $[p_1,p_4]$ at $v$.
\item In the second they have length one. Attach a $p_3$ at each $s_j$ and four paths of lengths $1,2,3,8$ at $v$.
\end{itemize}

\para{Two equal moments}
Both $E$ types have vacancy message $10/11$ by section 1. In either tree let $Z=\pp(X_{s_j}=1\mid X_v)$, the same random variable for all three arms. For example, in the first tree, given $X_v=0$, the two possibilities for the intervening vertex when $s_j$ is vacant give $Z=(10/11)/(2+10/11)$. The section 1 recurrence gives
\begin{center}
\begin{tabular}{lcccc}
\toprule
 & odds at $v$ & $Z(0)$ & $Z(1)$ & $\E Z^3$\\\midrule
first & $441/2048$ & $5/16$ & $10/21$ & $4625/104538$\\
second & $242/7225$ & $6/17$ & $0$ & $1800/42313$\\\bottomrule
\end{tabular}
\end{center}
In each tree $\E Z=850/2489$ and $\E Z^2=300/2489$. The probability of any event on a single exterior conditional on $X_v$ is affine in $Z$, with the same coefficients for the two trees. Thus the laws on any two exteriors agree. For a triple hitting all three, the difference of hit probabilities is $(3025/1777146)\,d_i d_j d_l$, where $d_i$ is the slope from the corresponding $s$ to leaf $i$. All are nonzero.

\para{Exact cancellation}
Write $D(E)$ for the sum of those slopes in a planted tree. For a leaf $D=-1/2$. For a nonleaf of vacancy message $u$, $D=-(1-u)\sum D(\mathrm{child})$. In $E_{11}$ the children's sum is
\[
               -1/2+2(1/5)+2(1/40)+1/20=0 .
\]
Thus summing over crossing triples gives zero despite each individual difference. This proves equality of the unflipped expectation. We make no inference here about the full distribution of the number of hits.
\newpage